%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=1.01in,vmargin=1.04in,footskip=19.5pt,includefoot]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,xcolor}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\newcommand{\symbfit}[1]{\boldsymbol{#1}}
\usepackage{tikz}
\usepackage[protrusion=false]{microtype}
\definecolor{ink}{RGB}{17,70,92}
\definecolor{shade}{HTML}{E4EFF1}
\definecolor{ruleink}{HTML}{4E5C67}
\colorlet{teal}{ink}
\colorlet{warm}{ink}
\colorlet{sand}{black!4}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,bookmarksopen=false,bookmarksdepth=2,
            pdfdisplaydoctitle=true,pdfpagemode=UseNone]{hyperref}
\def\AuthorNames{Minyu Chen and Guoqiang Li}
\def\AuthorBlock{%
  {\large
  \begin{tabular}{@{}c@{\qquad\qquad}c@{}}
    Minyu Chen & Guoqiang Li\\
    \normalsize Shenzhen Technology University &
    \normalsize Shanghai Jiao Tong University\\
    \normalsize\href{mailto:chenminyu@sztu.edu.cn}{\texttt{chenminyu@sztu.edu.cn}} &
    \normalsize\href{mailto:li.g@sjtu.edu.cn}{\texttt{li.g@sjtu.edu.cn}}
  \end{tabular}\par}}
\def\LeanSupplement{%
  \par\bigskip
  \noindent\textbf{Supplementary material.}
  For Lean~4 formalizations of selected arguments in this paper,
  see \url{https://github.com/Minkow/TensorIso}.\par}
\providecommand*{\AuthorNames}{}
\providecommand{\AuthorBlock}{}
\providecommand*{\SupportStatement}{}
\providecommand*{\ArtifactURL}{}
\newcommand{\IfSet}[2]{\ifx#1\empty\else#2\fi}
\hypersetup{pdfauthor={\AuthorNames},
  pdftitle={Fixed-Order Tensor Isomorphism over Finite Fields in q\textasciicircum\textbraceleft O\textunderscore d(m)\textbraceright\space Time via Affine Transport},
  pdfsubject={Fixed-order tensor isomorphism and affine transport on invariant subquotients},
  pdfkeywords={tensor isomorphism, finite fields, matrix groups, deterministic algorithms}}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{interface}{Interface}
\theoremstyle{plain}

\makeatletter
\long\def\@makecaption#1#2{%
  \vskip\abovecaptionskip
  \noindent\textbf{#1.}\enspace #2\par
  \vskip\belowcaptionskip}
\newcommand{\figurestart}{\refstepcounter{figure}}
\newcommand{\figurelegend}[1]{\par\@makecaption{\fnum@figure}{#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1\@addpunct{.}}\enspace\ignorespaces}
\makeatother
\makeatletter
\newcounter{algorithm}
\newenvironment{algorithmoutline}[1]{%
 \par\medskip\noindent\begin{minipage}{\linewidth}
 \hrule height .65pt\smallskip
 \refstepcounter{algorithm}\def\@currentlabelname{#1}\noindent\textbf{Algorithm \thealgorithm.\enspace #1}\par\smallskip
 \setlist[enumerate,1]{label=\arabic*.,leftmargin=1.7em,topsep=3pt,itemsep=2pt,parsep=0pt}%
 \setlength{\parindent}{0pt}\ignorespaces
}{\par\smallskip\hrule height .65pt\end{minipage}\par\medskip\ignorespacesafterend}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\kk}{\mathbb F_p}
\newcommand{\kq}{\mathbb F_q}
\newcommand{\cl}{\overline{\mathbb F}_p}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SU}{\mathrm{SU}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Trans}{\operatorname{Trans}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\size}{\mathrm{InSize}}
\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\Bcal}{\mathcal B}

\newcommand{\Wcal}{\mathcal W}

\newcommand{\slot}[1]{\langle #1\rangle_p}

\newcommand{\NN}{N_0}
\newcommand{\du}{\mathsf u}

\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rankp}{\operatorname{rank}_{\kk}}

\begin{document}
\begin{center}
  {\LARGE Fixed-Order Tensor Isomorphism over Finite Fields\\[3pt]
          in $q^{O_d(m)}$ Time via Affine Transport\par}
  \IfSet{\AuthorNames}{\medskip\AuthorBlock}
\end{center}
\begin{abstract}
\normalsize
We reduce tensor isomorphism of any fixed order $d\ge4$ over $\kq$
to the cubic transporter of Qiao and Zhang. With their bound, we
compute the full isomorphism coset of two tensors of side length $m$
in deterministic worst-case time $q^{O_d(m)}$. The reduction also
handles affine actions of prescribed matrix groups on invariant
tensor subquotients. The time is $q^{O_d(n)}\poly_d(\size)$, where
$n$ is the total dimension of the given representations.

A four-tensor can have full rank $m$ on every axis even though
every single contraction leaves ranks $O(m^{2/3})$. On each of
two output axes we find a canonical subspace of dimension at most
twice the mean rank after contraction. Quotienting by both kills
the tensor. Any surviving nonzero contraction, added to a uniform
one, would increase the expected rank, contradicting translation
invariance. On affine subquotients we recover the additivity needed
for this argument by interpolation. When a rank is large, we use the stabilizer of one
contraction to bound the cost of branching along a search path.
\end{abstract}
\input{article/01-problem}
\input{article/02-operations}
\input{article/03-natural}
\input{article/04-marks}
\input{article/05-interpolation}
\input{article/06-retention}
\input{article/07-field}
\input{article/08-contraction}
\input{article/09-degree}
\input{article/10-flags}
\clearpage
\input{article/11-recursion}
\input{article/12-applications}
\ifdefined\LeanSupplement\LeanSupplement\fi
\IfSet{\SupportStatement}{\paragraph{Acknowledgments.}\SupportStatement}
\phantomsection\label{disc:scope}
\pdfbookmark[1]{Disclosure of generative AI use}{disclosure}
\section*{Disclosure of generative AI use}
We used our agent framework, which includes GPT-Astra and Gemini-Neon,
to help design the algorithm and develop and check the proofs.
This work included the two-axis covering argument, interpolation on
the joint kernel of the pairings and the analysis of the running time
under successive group restrictions. The agents also helped us search
for counterexamples, check references and write, revise and typeset
the paper, including the appendices.
\clearpage
\appendix
\input{article/a-subspaces}
\input{article/b-structure}
\input{article/c-reproduction}

\input{article/13-references}
\end{document}

%% file: article/01-problem.tex
\section{Introduction}\label{sec:statement}

Let $x,y\in(\kq^m)^{\otimes4}$. An isomorphism is a tuple
$(g_1,g_2,g_3,g_4)$ in $\GL_m(q)^4$ sending $x$ to $y$ by the
tensor product action. Contract both tensors on the third axis.
For any nonzero covector $\ell$ we must have
\[
       (g_1\otimes g_2\otimes g_4)x_\ell=y_{g_3^{-T}\ell}.
\]
There are only $q^m-1$ choices for $g_3^{-T}\ell$. For each choice
the cubic algorithm of Qiao and Zhang
\cite[Thms.~8.1 and~8.10]{QZ} computes the coset of matches
of the two contractions in $q^{O(m)}$ time. Which matches
extend to the whole tensor?

Repeating this search on a basis could require
$|\GL_m(q)|=q^{m^2-O(1)}$ choices. We show how to use either the
stabilizer of one contraction or the column spaces of all of them
to keep the exponent linear. Affine actions arise already in this
extension problem.

\begin{theorem}[Affine tensor transport]\label{thm:main}
Assume the cubic transporter bound of Interface~\ref{int:cubic}.
Fix $d\ge4$. Let a matrix group $H$ over $\kq$ act on a labelled
direct sum of tensor products of length at most $d$. Each position
uses a given representation or its dual, with repetitions allowed.
The labels are fixed. On an invariant subquotient $Q$ allow a
translation given by a cocycle. Let $n$ be the total dimension of
the original representations, including a faithful one.

Given $x,y\in Q$, we compute
\[
      \Trans_H(x,y)=\{h\in H:h\cdot x=y\}
           \quad\text{in deterministic worst-case time}\quad
      q^{O_d(n)}\poly_d(\size).
\]
We report emptiness or return a representative $a$ and generators
of the full source stabilizer $H_x$, giving $aH_x$ in the original group.
\end{theorem}

For ordinary tensors $n\le 2dm$. The same bound applies to
homogeneous polynomials and alternating forms, even when the
characteristic divides $d!$ (Section~\ref{sec:applications}).

\subsection{Why an affine action occurs}\label{sec:fibre-example}

Let $Y$ be the third space and $A$ the product of the other three.
Writing $Y$ first, take $t\in Y$ with $\ell(t)=1$ and put
$U=\ker\ell$. Then
\[
            x=t\otimes x_\ell+z,\qquad z\in U\otimes A .
\]
Suppose we have matched $\ell$ and $x_\ell$ and pulled the target
back by one match. Every remaining candidate $s$ belongs to the
joint stabilizer of $\ell$ and $x_\ell$. Write $s_Y,s_A$ for its
actions. Then $s_Y t=t+b_s$ with $b_s\in U$ and $s_A x_\ell=x_\ell$.
The remaining tensor $z$ transforms by
\[
        z\longmapsto (s_Y|_U\otimes s_A)z+b_s\otimes x_\ell .
\]
Even when $s_Y|_U$ and $s_A$ are identities, every
$b_s\in U$ is possible under independent changes of basis.
If $x_\ell\ne0$, these maps send $0$ to $q^{m-1}$ different points.
The linear actions alone would leave only zero reachable.

\paragraph{The input.}
Let $q=p^e$ with $p$ prime. The group $H\le\GL(V_0)$ is given by
generators. We are given representations $V_1,\ldots,V_s$ on the
same generators, all over $\kq$. Put
\[
 n=\max\Big\{1,\dim_q V_0+\sum_{j=1}^s\dim_q V_j\Big\},
 \qquad
 Z=\bigoplus_{\alpha\in\mathcal A}
             \bigotimes_{j=1}^{k_\alpha}W_{\alpha j},
 \qquad 0\le k_\alpha\le d .
\]
A slot $W_{\alpha j}$ is some $V_i$ or $V_i^*$. The group fixes
each label $\alpha$. Repetitions of $V_i$ in any slots or labels
cost nothing further in $n$. We count a space serving both as
$V_0$ and as $V_i$ twice. An empty product means $\kq$.

The input gives invariant subspaces $P\le N\le Z$, quotient
coordinates on $Q=N/P$, points $x,y\in Q$ and translations on the
generators. Write $L_h$ for the induced linear action. We use left
actions and require
\[
             h\cdot z=L_h z+c_h,\qquad c_{gh}=c_g+L_g c_h .
\]
Relations in $P$ can involve several labels. The representations
and subspaces are promised valid, and the cocycle law is required
only in $Q$. The bit length $\size$ includes the field data,
matrices, bases, maps and points, all explicit. Group elements can
be returned as straight-line programs in the given generators.
On failure one further call with $y=x$ gives $H_x$ if desired.

\paragraph{Can one three-tensor suffice?}
Grouping two axes of a four-tensor introduces a space of dimension
$m^2$, even with the tensor product subgroup. The cubic bound then
gives only $q^{O(m^2)}$.
Grochow and Qiao~\cite{GQ} reduce fixed-order tensor isomorphism
to order three in polynomial time. They also give linear-length
reductions among problems on three-tensors~\cite{GQ4}.
Their orbit count~\cite[Rem.~4.1]{GQ} explains a limitation at
higher order.

Suppose a map sends each order-$d$ tensor of side $m$ to one
ordinary three-tensor of a common format $r_1\times r_2\times r_3$
over $\kq$, preserving and reflecting isomorphism. Distinct input
orbits must have distinct output orbits. Each input orbit under
independent basis changes has size at most $q^{dm^2}$, so
\[
          q^{m^d-dm^2}\ \le\ \#\{\text{input orbits}\}
                         \ \le\ q^{r_1r_2r_3}.
\]
Thus $\max_i r_i=\Omega_d(m^{d/3})$, already $\Omega(m^{4/3})$
for $d=4$. This count applies to a single encoding. We make
successive comparisons on labelled subquotients, using the
stabilizer returned by one comparison in the next. Each cubic
call uses $O_d(em)$ moving dimensions over $\kk$.

\paragraph{Ranks and averages.}
Sun~\cite{Sun} studies groups of class two and exponent $p$.
Ivanyos, Mendoza, Qiao, Sun and Zhang~\cite{IMQSZ} treat $p$-groups
of Frattini class two, using ordinary and noncommutative rank.
We use constructive noncommutative rank~\cite{IQS} to compute
canonical subspaces over arbitrary finite fields.

Average-case results include alternating matrix spaces~\cite{BLQW}
and cubic forms~\cite{GQT}. For four-tensors, Li, Li, Qiao, Tao
and Wang~\cite[Thm.~1.3]{LLQTW} give a randomized $\poly(m,q)$-time
algorithm correct for a $1/\poly(q)$ fraction of source tensors,
for fixed $q$ and sufficiently large $m$. Below we average over
the contractions of \emph{one fixed input}. We compute the averages
exactly for every input.

\subsection{Two small subspaces from contractions}\label{sec:ordinary}

Consider
\[
       \sum_{i,j,k=1}^b e_{ijk}\otimes f_i\otimes g_j\otimes h_k ,
       \qquad a=b^3 .
\]
Here the first axis has a basis indexed by triples, and the others
have dimension $b$. Its first flattening has rank $a$.
Fixing any nonzero covector on any other axis leaves first rank
$b^2=a^{2/3}$. Adding four rotations in different summands
makes every original rank full while keeping all ranks after
one contraction small. A search that spends $q^{O(a)}$ choices to remove
$\Theta(a^{2/3})$ dimensions at a time would yield only a
$q^{O(a^{4/3})}$ bound. We use the small ranks to find subspaces
that account for \emph{every} contraction at once.

For a tensor $u$, let $\operatorname{supp}_i(u)$ be the column
space of the flattening with axis $i$ as output. For
$x\in X_1\otimes X_2\otimes Y\otimes Z$, a \emph{cover} is a pair
$W_i\le X_i$ such that $x$ vanishes in
$(X_1/W_1)\otimes(X_2/W_2)\otimes Y\otimes Z$.

A matrix space of maximum rank $r$ admits a canonical common zero
block of total row and column codimension at most $4r$
\cite[Lems.~E.19 and~E.30]{QZ}. See also
\cite[Lems.~6.5 and~6.6]{BCLSZ} for the dimension bounds.
Applied to the first flattenings of $x_\ell$, this puts the second
constraint in $X_2\otimes Z$. A \emph{line} there can use all of
$X_2$, as $\sum_j e_j\otimes z_j$ does for a basis $(e_j)$ and
independent $z_j$. The next result puts both constraints in the
original spaces.

\begin{proposition}[Two small canonical constraints]\label{prop:ordinary}
Let $x\in X_1\otimes X_2\otimes Y\otimes Z$ over $\kq$, where $Z$
may be a product of further spaces. For $\ell$ uniform on $Y^*$,
including zero, put
\[
 D_{i\ell}=\operatorname{supp}_i(x_\ell),\qquad
 \mu_i=\mathbb E_\ell\dim D_{i\ell},\qquad
 r_i=\max_\ell\dim D_{i\ell}\qquad(i=1,2).
\]
There is a cover $(W_1,W_2)$ covariant under changes of the
individual bases with
\[
             \dim W_i\le 2\mu_i\le 2r_i(1-|Y^*|^{-1}).
\]
In particular $\dim W_i\le2r_i-1$ when $r_i>0$.
Such a pair can be computed deterministically in time
$q^{\dim_q Y}\poly(\size)$. Covariance includes simultaneous or
dual changes on identified spaces.
\end{proposition}

\begin{proof}
For each $i$ take the largest subspace $W_i$ maximizing
\[
           F_i(W)=2\mathbb E_\ell\dim(W\cap D_{i\ell})-\dim W .
\]
For fixed $D$ we have $(U\cap D)+(V\cap D)\le(U+V)\cap D$.
The dimension formula therefore makes $F_i$ supermodular.
Sums and intersections of maximizers are maximizers, giving a
unique largest one and hence covariance. Comparison with zero
gives $\dim W_i\le2\mu_i$. At $\ell=0$ the rank is zero.

Write $\bar D_{i\ell}$ for the image in $X_i/W_i$. For any
nonzero $J\le X_i/W_i$, let $\widetilde J$ be its inverse image.
Maximality under inclusion gives the strict inequality
\[
    2\mathbb E_\ell\dim(J\cap\bar D_{i\ell})-\dim J
       =F_i(\widetilde J)-F_i(W_i)<0 .
\]
The strict half-dimension bound persists with $\bar D_{i\ell}\otimes Z$
in place of $\bar D_{i\ell}$ for every nonzero
$J\le (X_i/W_i)\otimes Z$.
Indeed, filter $Z$ by the initial segments of a basis.
Each layer of the intersection embeds in the intersection of the
layers. Apply the inequality on each nonzero layer of $J$ and sum.

Flatten $x_\ell$ after taking both quotients, obtaining $M_\ell$
with column space in $\bar D_{1\ell}$ and row space in
$\bar D_{2\ell}\otimes Z$. For any two matrices of this shape,
\begin{align*}
 \rank(M+M')\ge{}&\rank M+\rank M'\\
     &-\dim(\im M\cap\im M')-\dim(\im M^T\cap\im (M')^T).
\end{align*}
Stacking the maps loses the row intersection. Adding their two
outputs loses at most the column intersection.

Now fix $\ell$ with $\rank M_\ell=r>0$ and choose $\ell'$ uniformly.
Each expected loss for $M_\ell,M_{\ell'}$ is strictly less than
$r/2$, by applying the strict inequality to the column and row
spaces of $M_\ell$. Consequently
\[
    \mathbb E_{\ell'}\rank M_{\ell+\ell'}
       =\mathbb E_{\ell'}\rank(M_\ell+M_{\ell'})
       >\mathbb E_{\ell'}\rank M_{\ell'} .
\]
Translation by $\ell$ permutes $Y^*$, a contradiction. Thus
\emph{every} $M_\ell$ vanishes. Contractions separate tensors, so
$(W_1,W_2)$ covers $x$.

Appendix~\ref{app:list} computes these largest maximizers in time
polynomial in $|Y^*|$ and $\size$. For the stated one-scan time
bound, Appendix~\ref{app:weighted} uses just $\mu_1,\mu_2$ from
the scan and solves a weighted problem on the basis slices of $x$.
It may return a different cover.
\end{proof}

Section~\ref{sec:ordinary-node} uses two features of this argument.
We may optimize with any spaces containing the actual supports.
Their largest maximizers still give the strict intersection bound.
The only identity we need between the projected matrices is
$M_{\ell+\ell'}=M_\ell+M_{\ell'}$.

\paragraph{What the maximizer finds.}
For the four rotations take $X_i=L_i\oplus H_i$ with
$\dim L_i=b\ge2$ and $\dim H_i=b^3$. In the summand with $H_i$
at $i$ and $L_j$ at all $j\ne i$, put any isomorphism
$\phi_i:\bigotimes_{j\ne i}L_j^*\to H_i$. Sum these four tensors
and add an arbitrary tensor in $\bigotimes_i L_i$.
All flattenings on one axis have full rank. At $i$, using a large
space at another position isolates all of $L_i$, while projection
to $H_i$ gives the image of $\phi_i$.

Contract at $j\ne i$. The support at $i$ lies in $L_i$ plus the
image under $\phi_i$ obtained by fixing $\ell|_{L_j}$ at $j$,
so its dimension is at most $b+b^2$. Whenever this restriction
is nonzero, a third large space shows that the support contains
$L_i$. This happens with probability $1-q^{-b}>1/2$.
Adjoining a missing direction of $L_i$ would increase $F_i$
by at least $2(1-q^{-b})-1>0$, so $W_i$ contains $L_i$.

Modulo $L_i$, the images associated with the $b$ covectors of any
basis of $L_j^*$ form a direct sum. Their intersections with any
given $J\le H_i$ thus have total dimension at most $\dim J$.
Averaging over ordered bases and allowing the zero restriction
bounds the mean intersection by $(1-q^{-b})\dim J/b$.
This is strictly less than $\dim J/2$ for $J\ne0$.
Hence $W_i=L_i$, independently of the four isomorphisms and
the tensor on the small spaces.

The graphs of linear maps $L_i\to H_i$ alone give
$q^{b^4}=q^{a^{4/3}}$ candidate images of a $b$-space.
The largest maximizer recovers $L_i$ in $q^{O(a)}$ time.

%% file: article/02-operations.tex
\section{Outline of the proof and the cubic case}\label{sec:interfaces}

\subsection{How much does one match determine?}\label{sec:overview-match}

Start with the product of the full general linear groups on
$X_1,X_2,Y,Z$. Let $a_i=\dim X_i$ and choose $Y$ with
$\dim Y\le\min(a_1,a_2)$. We explain one step for an ordinary
four-tensor. Its stabilizers will already take us outside this case.

\paragraph{When all contractions have small ranks.}
Suppose the two ranks are at most $\eta a_i$ on their respective
axes for every $\ell$, where $\eta$ is a small constant.
Proposition~\ref{prop:ordinary} gives $W_i$ of dimension
at most $2\eta a_i$. Compute the spaces for each input. The
algorithm can examine all $q^{\dim Y}$ contractions to do this
without trying any correspondence between them. Every isomorphism
must carry the source spaces to the target spaces. For the full
general linear groups, a change of adapted bases gives one match
whenever the dimensions agree.

Pull the target back by this match. Both tensors now lie in the
last space of the following flag, with $R=Y\otimes Z$.
\[
 0\ \le\ W_1\otimes W_2\otimes R\
   \le\ W_1\otimes X_2\otimes R\
   \le\ (W_1\otimes X_2+X_1\otimes W_2)\otimes R .
\]
Every layer uses $W_1$ or $W_2$. Thus every comparison still of
order four has a much smaller axis. Process the outer quotient
first. Its full answer is a coset, which gives just one affine
problem on the next fibre, as in Section~\ref{sec:fibre-example}.
The shears between the layers stay in the group.

\paragraph{When one contraction has large rank.}
Suppose instead that $x_\ell$ has rank greater than $\eta a_1$
at $X_1$. Try the image of $\ell$ and use the cubic algorithm to
match $x_\ell$. In each successful coset we still have to check
the original equation. What have we gained for this check?

Let $S$ stabilize $\ell$ and $x_\ell$ and let
$R_\ell=\operatorname{supp}_1(x_\ell)$. Any element of $S$
acting trivially on $X_2$ and $Z$ fixes $R_\ell$ pointwise.
Indeed it fixes each vector obtained by evaluating the other
two positions of $x_\ell$. For this kernel every nontrivial simple
section of $X_1$ must therefore occur in $X_1/R_\ell$ and has
dimension at most $a_1-\dim R_\ell$.

The dimension of $X_1$ itself may stay unchanged. For example, take
$x_\ell=\sum_{i=1}^a e_i\otimes f_i\otimes z$ for two bases and a
nonzero $z\in Z$. The subgroup fixing $z$ satisfies
$g_1g_2^T=I_a$. Both projections are still $\GL_a(q)$, but the
choice of one matrix determines the other. We call positions
sharing one natural group action up to duality \emph{linked}.
A new link can pay for the image of $\ell$ even at full rank.

\subsection{How to contract a class}\label{sec:overview-readings}

To repeat the argument we must work in the subgroup just obtained,
often on a subquotient. Here even the rank of a contraction can
depend on the choice of a representative. Let $\GL(V)$ act on
$\End(V)=V\otimes V^*$ by conjugation. Fix nonzero $y\in Y$ and
$z\in Z$ and quotient $\End(V)\otimes Y\otimes Z$ by the line
spanned by $I_V\otimes y\otimes z$. At $\ell(y)=1$ two lifts of
the zero class give first ranks $0$ and $\dim V$.

There is still information intrinsic to the class. Replacing a
matrix $A$ by $A+\lambda I_V$ preserves
\[
                      w(Av)\qquad\text{whenever } w(v)=0 .
\]
These evaluations determine $A$ modulo scalars. In fact, an operator
invisible to all of them sends each $v$ into its own line. Applying
this to basis vectors and their pairwise sums shows that its
diagonal entries are equal. Equivalently, the tensors $w\otimes v$
with $w(v)=0$ span the kernel of evaluation on $V^*\otimes V$.

\paragraph{Several pairings.}
Section~\ref{sec:structure} reduces the large actions to natural
classical groups. One group may act at several positions. A row
and a column for that group give one pairing. A preserved form
can impose several pairings. We work over $k=\kk$ to allow
additive maps.

From the affine point $\wh x=(x,1)$ we obtain coordinates by
applying $d$ local projections on disjoint blocks. Each surviving
term uses every block once. The last coordinate of $\wh x$ is
killed, but its contribution through the translation is retained.
We call the resulting evaluations \emph{readings}. They are
independent of the lift, initially defined only on independent
directions satisfying the pairing and singularity conditions.

For the required pairings $B_e$, the admissible pure tensors
span $\mathcal T_0=\bigcap_e\ker B_e$. Why does each reading $F$
respect all relations on this span? Fixing one block
allows a common lift as we vary another position. This gives
linearity in one variable at a time on the admissible inputs.

To see how to remove one pairing, fix all but a row $w$ and a
column $v$. Take $e^*(e)=1$ on a spare coordinate, so
$w(e)=e^*(v)=0$. With $t=-w(v)$ form
\[
       H(w,v)=F(w+e^*,v+te)-F(w,te)-F(e^*,v).
\]
All three pairs on the right are admissible, with zero inputs
assigned zero.
This formula is linear in $v$. A second formula linear in $w$
differs from it by an additive function of $t$
(Lemma~\ref{lem:remove-edge}), so $H$ is linear in both variables.
Iterating gives a unique linear reading on $\mathcal T_0$.
Composing with a retraction onto $\mathcal T_0$ gives an ordinary
multilinear extension $T$. We use its covariance only under the
subgroup fixing the auxiliary coordinates of the retraction.

\subsection{Repeated positions and additivity}\label{sec:overview-pairs}

A scalar identity has full rank and is fixed by every conjugation.
A large rank due to a pairing alone tells us nothing about the
stabilizer. We therefore test pairs of positions of a repeated
output factor \emph{before} choosing the auxiliary coordinates.

With two positions free we see operators modulo scalars.
Section~\ref{sec:values} tests whether small collections of them
act through a field on almost the whole space. Pairs without a
scalar ambiguity are tested directly for small joint image.
Failure gives a comparison one degree lower. On success the fields
embed compatibly in a common extension $E$ of the matrix field $K$.
The values in $E/K$ depend linearly on the admissible span at the
other $d-2$ positions. Nonzero values give a comparison two degrees
lower. Merging all common Frobenius choices leaves at most one
coset for verification, with a proper subgroup.

For zero field values, each relevant pair matrix has small rank
after a unique scalar correction when needed. At output $i$ we
subtract only the corrections incident with $i$. A correction on
a disjoint pair could have arbitrary rank on the pair being tested.
The tensors for different outputs can now differ off the admissible
tuples.

Contract $T$ at a third position with $v$. If every corrected
support is small, a new retraction with auxiliary directions in
their annihilators gives a single extension $B_v$ supported in all
of them at once. We can avoid the supports for $v,w,v+w$ with
the same retraction. Thus on the whole tensor product
\[
                            B_{v+w}=B_v+B_w .
\]
This recovers the identity used in Proposition~\ref{prop:ordinary}.
For a large corrected support we compare the full uncorrected
contraction. Its stabilizer preserves the corrections by uniqueness.

\subsection{Returning to the original equation}\label{sec:overview-budget}

The cover makes every full reading away from the two constraints
zero. There can still be a nonzero class on the remaining large
spaces. On the corresponding layer of the span of the source
orbit, every product of $d$ differences $h_i-1$ on disjoint
blocks acts as zero. Section~\ref{sec:detect} shows that its simple
sections occur in tensor products of degree at most $d-1$.
Powers of an annihilator ideal give actual lower-degree problems
even for nonsplit extensions. Under the full subspace stabilizer,
every layer that still needs a degree-$d$ comparison has a smaller
axis, just as in the flag of Section~\ref{sec:overview-match}.

\paragraph{Why the exponent is linear.}
Follow a path at one degree through the natural classical groups. Write $\NN=en$ for the original dimension over
$k$ and $u_i$ for the current dimension of position $i$ over $k$.
For columns we take the span over the matrix field before measuring
dimension over $k$. We choose the positions so that the frame of vectors and covectors
used for a comparison costs $p^{O_d(u)}$ branches for an output
of dimension $u$.

By the next such stage the total dimension drops by at least
$\delta u$ for a fixed $\delta>0$, the output becomes linked to
another factor, or it becomes self-dual over $k$. Otherwise an
independent perfect subgroup survives in the stabilizer.
This forces the pair tests to pass (Proposition~\ref{prop:fail}).
Inside this subgroup a special linear group has fixed space
of dimension at most $2\delta u$ (Lemma~\ref{lem:pure}).
For an output occurring once after contraction every column
would be fixed, ruling out rank above $2\delta u$.

When the action repeats, freeze all but two of its positions.
The corrected map intertwines a large special linear subgroup
fixing the frozen inputs. Its rank is below $u/100$, smaller
than every nontrivial simple summand of its target. Its image
is therefore fixed. Varying the subgroup and then the frozen
inputs confines all columns to the original small fixed space
(Lemma~\ref{lem:ordinary-charge}).

Write $i\sim j$ for linked positions. For the frame choices consider
\[
 \Psi=(d+1)\sum_i u_i+
       \sum_{i\text{ not self-dual}}u_i+
       \sum_{i<j,\ i\not\sim j}\min(u_i,u_j).
\]
Suppose a position retains more than half its dimension in a
simple section. That section occurs just once. Thus if two
previously linked positions both retain more than half, their
new sections still agree up to duality. In the same way a
self-dual position retaining more than half stays self-dual.

Let $\Delta_i$ be the loss of dimension at $i$ and put
$\Delta=\sum_i\Delta_i$. Breaking an old link can increase its
term by at most $\Delta_i+\Delta_j$, since at least one position
halves. A return to non-self-dual type costs at most $\Delta_i$.
Together these increases cost at most $d\Delta$. Thus $\Psi$
decreases by at least $\Delta$ \emph{plus} the contributions of
the newly linked pairs and newly self-dual positions, valued at
their new dimensions. Linked positions have equal dimensions.
If $\Delta<\delta u$, a new event at the output contributes
more than $(1-\delta)u$.
Consequently the sum of $u$ over the frame choices on a path is
$O_d(\NN)$, including the last choice once.

The full potential \eqref{eq:potential} adds terms for the matrix
fields and group orders. It bounds the sum of $\log_p[J:D]$ for
all reductions from a joint image $J$ to a classical product $D$.
It drops by at least one even for a proper restriction from a
field comparison with no branching. Thus the depth is $O_d(\NN)$,
and the product of the numbers of children along a path is
$p^{O_d(\NN)}$. Work returning one coset contributes only to the
cost of that node. There are at most $d-3$ strict degree drops.
Equation~\eqref{eq:cost-recursion} accounts for the fixed coordinates
of $E/K$ in those calls. See Figure~\ref{fig:dependencies}.

\clearpage
\begin{figure}[!ht]
\figurestart\label{fig:dependencies}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
 part/.style={align=center,inner sep=2pt,minimum height=.89cm,
              font=\normalsize},
 flow/.style={->,draw=ink,line width=.53pt,
              shorten >=2pt,shorten <=2pt}]
\node[part] (survive) at (0,3.30)
 {An independent action\\\hyperref[sec:transition]{Section~\ref*{sec:transition}}};
\node[part] (legal) at (5.72,3.30)
 {Linear readings on $\mathcal T_0$\\\hyperref[prop:top-functional]{Proposition~\ref*{prop:top-functional}}};
\node[part] (cover) at (11.44,3.30)
 {Two small subspaces\\\hyperref[prop:ordinary]{Proposition~\ref*{prop:ordinary}}};
\node[part] (pairs) at (0,1.65)
 {Test a pair of positions\\\hyperref[sec:values]{Section~\ref*{sec:values}}};
\node[part] (contract) at (5.72,1.65)
 {A contraction or a cover\\\hyperref[thm:ordinary-node]{Theorem~\ref*{thm:ordinary-node}}};
\node[part] (flags) at (11.44,1.65)
 {Solve along a flag\\\hyperref[sec:detect]{Sections~\ref*{sec:detect}--\ref*{sec:stabilizer}}};
\node[part] (time) at (5.72,0)
 {Bound the search tree\\\hyperref[sec:algorithm]{Section~\ref*{sec:algorithm}}};
\foreach \a/\b in {survive/pairs,legal/pairs,
  legal/contract,cover/contract,pairs/contract,contract/flags,
  pairs/time,contract/time,flags/time}
 \draw[flow] (\a) -- (\b);
\end{tikzpicture}
\par\raggedright
\figurelegend{The main dependencies after the group reduction.
Arrows point from a result to a use. Both tests use the
independent action of Section~\ref{sec:transition}.
Algorithm~\ref{alg:article} gives the order of the comparisons.}
\end{figure}

\paragraph{Constants.}
Keep $\NN=en$ fixed under subgroup and slot restrictions within
one degree. Let $c_0>12$ and $C_*>\max(c_0+1,128)$ be sufficiently
large absolute constants for the structural algorithm in
\cite[\S5 and App.~B.3]{QZ}, which gives no numerical value
for the primitive-group threshold. Put
\begin{align}
 \delta&=\frac{10^{-12}}{(d+1)^3},\qquad
 \beta=10\delta,\qquad l=100(d+1)^3,\label{eq:constants}\\
 A_d&=10^{14}(d+1)^3(1+\lceil c_0\rceil+\lceil C_*\rceil),
       \qquad T_d=(A_d+6)\NN .\label{eq:cutoff}
\end{align}
Here $\delta$ measures dimension loss, $\beta$ bounds the rank
errors in the pair tests and $l$ bounds the dimension of a test
space. For natural dimension $a>A_d$ we use
\begin{equation}\label{eq:margins}
 \begin{gathered}
   A_d^{-1}\le\delta/100,\quad 2\delta<\beta,\quad
   \beta+(2l+d)/a<1/100,\\
   (a-l-2)/2>20(d+1)^3,\quad
   8\delta a<(a-l)/100,\quad 0.98(a-l)>64(d+1).
 \end{gathered}
\end{equation}
They already hold for $A_d=10^{14}(d+1)^3$, the explicit cutoff
used in Appendix~\ref{app:structure}. The larger cutoff in
\eqref{eq:cutoff} also ensures $A_d>C_*d$ and $T_d>c_0\NN$.

\subsection{Prime-field instances and the cubic bound}

Write $\slot V$ for restriction of scalars from $\kq$ to $k=\kk$.
We prove Theorem~\ref{thm:main} also for tensor products over $k$
of the $\slot{V_j}$ and their prime-field duals, with arbitrary
invariant $k$-subquotients and affine translations. Here $n$ is
unchanged. This form allows the additive translation kernels that
occur below. Applying the inverse field automorphism on the
additive space removes any entrywise field twist.

\paragraph{Changing the tensor ground field.}
For $r>0$ the natural map on pure tensors gives a surjection
of $kH$-modules
\begin{equation}\label{eq:balance}
 \slot{W_1}\otimes_k\cdots\otimes_k\slot{W_r}
       \ \twoheadrightarrow\
 \slot{W_1\otimes_{\kq}\cdots\otimes_{\kq}W_r}.
\end{equation}
Its kernel imposes the scalar-balancing relations. Compute the
matrix in prime-field bases and take inverse images of $N,P$.
For $r=0$ use $e$ copies of the empty word over $k$.
The trace pairing $\ell\mapsto\Tr_{q/p}\circ\ell$ identifies the
underlying duals even when $p\mid e$. Each nonempty source summand
has dimension at most $(en)^d$, polynomial in the explicit input
for fixed $d$.

\paragraph{Which dimensions count?}
From now on tensor products are over $k$. We call a subquotient
a \emph{section}. Within one degree, keep the faithful space and
the original list of representations, restricting their actions
to the current subgroup. A slot may become a section $U_i/R_i$
of a listed space $V_i$ or its dual. For example, the presentation
\[
              V_1\otimes V_2\ \longleftarrow\
         U_1\otimes U_2\ \longrightarrow\
                         (U_1/R_1)\otimes(U_2/R_2)
\]
uses the inclusion on the left and the quotient map on the right.
Tensoring such presentations, reversing the arrows for duality
and taking inverse images for further sections expresses each
comparison on the original spaces. These maps need only be
$k$-linear. The dimensions of repeated slots and fixed copies
never enter the sum a second time.

For a comparison defined on a group image, pull back the action
and translations to its full preimage. The kernel fixes the source
and every lift of a solution is a solution. When a fibre translation
is defined only on the actual subgroup, keep that subgroup.
These conventions give precisely the input required at degree
three.

\begin{interface}[Cubic transport]\label{int:cubic}
Let $H$ be given by generators on an explicit faithful space over
$k=\kk$. On the same generators let there be a list of representations
over $k$. Their total dimension $N$ counts the faithful space
and each listed representation once. A word is a product of at
most three of these spaces or their duals, with repetitions allowed.
The empty word is $k$.
The input supplies a labelled direct sum of words, invariant subspaces
$P\le N'\le Z$ with quotient coordinates, two points of $N'/P$ and
generator translations satisfying the cocycle law there. Relations
may mix labels, which the group fixes individually.
The output is emptiness or a representative and generators of the
full source stabilizer, in the original group with straight-line
programs. For bit length $S\ge2$ including the field data, the
deterministic worst-case bound is
\begin{equation}\label{eq:base}
                         p^{C_3 N} S^{k_3}
\end{equation}
for absolute constants $C_3,k_3$ independent of $p,N,S$.
\end{interface}

Interface~\ref{int:cubic} is the prime-field hypothesis taken from
Qiao and Zhang \cite[Def.~25, Thm.~8.10]{QZ}, version~1.
In our calls $N\le\NN$, except for the separate comparison of
forms with $N\le2\NN$ in Section~\ref{sec:data-cost}. A moving
multiplicity space would count as a representation and a factor.
We use only fixed copies.

Appendix~\ref{app:structure} supplies the group computations below
and an alternative to the structural algorithm of \cite{QZ}.
Both approaches require Interface~\ref{int:cubic}.
Lemma~\ref{lem:glue} adapts the relative Frobenius argument of
\cite[Lem.~E.14]{QZ}. Appendix~\ref{app:reproduce} describes the
finite checks.

\begin{interface}[Group computations]\label{int:operations}
For generator actions on prime-field spaces of total dimension $u$,
one faithful, compute orders, membership with straight-line programs,
generator compression, kernels and lifts for the given actions.
For a slot, find a proper nonzero invariant subspace, find a
nontrivial transitive system of direct summands, or certify
irreducibility and linear primitivity. Given natural coordinates
and the form, construct the classical group generators also on a
nondegenerate complement. The cost is $p^{O(u)}$ times a polynomial
in the explicit data. Given a subgroup by generators with index at most $I$,
one can enumerate coset representatives with a further polynomial
factor in $I$.
\end{interface}

For these routines see Appendix~\ref{app:operations} and
\cite[\S\S3.5--3.8, Thm.~5.1, App.~B]{QZ}. Our vector domains
have size at most $p^{O_d(\NN)}$. Each coset traversal below
comes with a bound on its actual index.

\subsection{Cosets and affine fibres}\label{sec:fibres}

Successive restrictions to stabilizers are central to the graph
isomorphism algorithms of Luks~\cite{Luks} and Babai~\cite{Babai}.
For group isomorphism, Brooksbank, Grochow, Li, Qiao and
Wilson~\cite{BGLQW} combine group filters with combinatorial
refinement. Here we have to retain the translations between
layers, as the example of Section~\ref{sec:fibre-example} shows.

\begin{lemma}[Fibre and union]\label{lem:fibre}
Let $U\le Q$ be invariant for the linear action. Suppose the
transporter modulo $U$ is $aS$. To obtain the full answer,
transport $0$ to $a^{-1}\cdot y-x$ in $U$ under the action
\begin{equation}\label{eq:fibre}
             u\longmapsto L_su+s\cdot x-x,\qquad s\in S ,
\end{equation}
and left multiply the result by $a$.

If a complete transporter is a union of nonempty cosets $a_iS_i$,
its source stabilizer is generated by the $S_i$ and the elements
$a^{-1}a_i$ for any one representative $a$ in the union.
\end{lemma}
\begin{proof}
Since $S$ stabilizes $x+U$, the change of origin $u\mapsto x+u$
gives \eqref{eq:fibre}. The condition $(as)\cdot x=y$ becomes
$s\cdot x-x=a^{-1}\cdot y-x$. For the second assertion multiply
the union on the left by $a^{-1}$. The result is a group containing
each indicated generator, and every member is a product of them.
\end{proof}

A chain $Z_j$ in the ambient space induces the chain
$((Z_j\cap N)+P)/P$ in $Q$. Each layer is a section of
$Z_j/Z_{j-1}$. Starting at the outer quotient, each nonempty
answer gives one next problem, even when relations mix labels.

\paragraph{Kernels of additive maps.}
For a homomorphism into a large additive $k$-space, choose
independent generator images spanning the image and lifts $u_i$.
For each generator $g$ express its image in that basis and let
$w_g$ be the corresponding word in the $u_i$. The normal closure
of the $gw_g^{-1}$, $[u_i,u_j]$ and $u_i^p$ is the kernel.
Indeed these elements map to zero, and the quotient they define
is elementary abelian of order at most the image order.

\begin{lemma}[Invisible translations]\label{lem:trans}
For a single product let $\pi:H\twoheadrightarrow J$ be the joint
action on its slots and $R=\ker\pi$. The additive subgroup $E=c(R)$
is invariant under the linear action and $J$ acts affinely on $Q/E$.
From the full answer modulo $E$ one recovers the full answer in $Q$
in additional time $p^{O_d(\NN)}\poly_d(\size_{\rm cur})$.
\end{lemma}
\begin{proof}
The linear action of $R$ is trivial, so $c|_R$ is additive and
$c_{hrh^{-1}}=L_hc_r$. Compute $E$, lifts and $R_0=\ker(c|_R)$
as above. Use the preimage of $E$ as the new denominator.

An empty reduced transporter implies emptiness. Otherwise pull
the reduced answer back to $aS$ in $H$. Choose $r\in R$ and, for each generator $s$
of $S$, choose $r_s\in R$ with
\[
                  c_r=y-a\cdot x,\qquad c_{r_s}=x-s\cdot x .
\]
Then $ra$ is a representative. The $r_s s$ fix $x$ and map
onto generators of the source stabilizer in $J$. Together with
generators of its full kernel $R_0$ in $H_x$ they generate $H_x$.
\end{proof}

For example, let an invisible copy of $(\kk,+)$ translate $\kq$
by the prime subfield. Its orbit at zero is $\kk$. Replacing $E$ by its $\kq$-span in
Lemma~\ref{lem:trans} would accept every target when $e>1$.

%% file: article/03-natural.tex
\section{Reduction to a product of natural groups}\label{sec:structure}

Write $u_i$ for the \emph{prime-field} dimension of slot $i$ in a single product of degree $d$, so $u_i\le\NN$. Denote the joint image on the slots by $J$ and the projection onto slot $i$ by $J_i$. All structural restrictions in this section use the full preimage under the given group, and any index that is enumerated refers to an actual coset decomposition. In particular a scalar not in the group is never added to a comparison.

We will either eliminate a slot, split one under a subgroup of
controlled index, or obtain the product in \eqref{eq:index}.
Here we use a specialization of the structural algorithm in
\cite[Thms.~5.2--5.3, App.~B.3]{QZ}, based on
\cite[Prop.~5.7]{JP} and \cite[Thms.~3.1--3.2]{HMPQ}.
Appendix~\ref{app:structure} reaches the same three outcomes without
this algorithm. All logarithms of indices below are to base $p$.

\begin{interface}[Large primitive slots]\label{int:struct}
Suppose $J$ is given faithfully on an ordered direct sum of
irreducible linearly primitive $k$-slots of dimensions $u_i$.
Write $U=\sum_i u_i$ and assume $|J_i|>p^{c_0 u_i}$ for every $i$.
With the constants of \eqref{eq:cutoff}, the following data are
available deterministically in time $p^{O(U)}$ times a polynomial in
the explicit input.
\begin{enumerate}
\item For each $i$, generators of a normal quasisimple
$S_i\unlhd J_i$ with $[J_i:S_i]\le p^{5u_i}$ and an explicit
decomposition into $m_i$ copies of a standard $S_i$-module.
The module is a classical natural letter over its matrix field,
viewed over $k$, or a fully deleted alternating module.
In the latter case the letter permutation action of $S_i$ and the
coordinates on the deleted module are supplied.
\item A normal central product $C\unlhd J$ of quasisimple factors
on disjoint nonempty supports, with $[J:C]\le p^{(c_0+1)U}$.
The data include generators, supports and diagonal identifications
of the simple central quotients. On a supported slot $i$ the
projection of the corresponding factor is $S_i$.
\item The product $D$ of the classical factors of $C$ whose simple
central quotients have order greater than $p^{C_* U}$ is normal
in $J$. Each classical $S_i$ above this threshold modulo its center
occurs in $D$. For these factors one obtains the fields, natural
matrices, changes of coordinates realizing the links and maps from
the full preimages. The selected dimensions are at least $64$, and
the Witt indices in formed type at least $32$.
\end{enumerate}
\end{interface}

The partial sums of the input slots form a composition flag.
The graded action is faithful, each slot is a single primitive
block and the block permutation action is trivial. Thus the
block kernel of \cite[Thm.~5.2]{QZ} is exactly $J$, and their
dimension parameter here is $U\le d\NN$. Each invocation is a fresh
application to that joint image. The larger cutoff $T_d$ in
\eqref{eq:cutoff} stays fixed throughout the degree problem. In the alternating case
we use the permutation on $S_i$ in \cite[Thm.~5.3]{QZ},
where its multiplicity action is trivial. Only the index of $C$
is guaranteed in the general situation. We check below why it
bounds the index of $D$ in our application.

\subsection{Preliminary reductions}

If some $|J_i|\le p^{T_d}$, enumerate that image and use its kernel. The fixed letter expands in a basis and degree drops. On every other call use Interface~\ref{int:operations} to test for a proper invariant subspace or a permuted direct-sum decomposition over $\kk$. A proper subspace gives two successive fibre problems. If $j\ge2$ equal blocks are permuted transitively, take a subset of $\lfloor j/2\rfloor$ of them. The setwise stabilizer has index at most $2^j$ by the action on subsets. Enumerate this index and use the two sums of blocks. Each child has new dimension at most $2u_i/3$ at that slot. All costs of computing the stabilizer can also use this subset domain.

Now suppose all slots are irreducible and linearly primitive.
The strict inequalities $|J_i|>p^{T_d}>p^{c_0u_i}$ allow
Interface~\ref{int:struct}. We first dispose of two cases, acting
on one slot.
\begin{enumerate}
\item If $m_i>1$, enumerate $J_i/S_i$ and filter the copies successively under the preimage of $S_i$. Every new dimension here is $u_i/m_i\le u_i/2$.
\item For an alternating group on $t$ letters with one copy of the fully deleted permutation module, enumerate $J_i/S_i$. Use the returned permutation action. In $S_i$ stabilize a subset of $\lfloor t/2\rfloor$ letters at index at most $2^t$. In the sum-zero module modulo its intersection with the constants, vectors of sum zero supported on this subset give a submodule of dimension $\lfloor t/2\rfloor-1$. Indeed it meets the constant space trivially. The two resulting dimensions are at most $3u_i/4$ for $t\ge8$, since $u_i$ is $t-1$ or $t-2$. The threshold ensures $t\ge8$.
\end{enumerate}
Restart the reduction on each new single comparison.
For an enumerated index $I$ and $s$ resulting sections per coset,
$\log_p(Is)=O(u_i)$ and the dimension loss in each section is
$\Omega(u_i)$. A plain invariant split costs just two children,
with a loss of at least one dimension each. We never enumerate the
permutation group on a system of many small blocks.

\subsection{The natural node}

The remaining case has $m_i=1$ and all components classical. Write $K_i=\mathbb F_{p^{f_i}}$ for the field of the natural matrices and $a_i$ for their dimension over $K_i$. Then
\begin{equation}\label{eq:natural}
        u_i=f_i a_i,\quad |S_i|\le p^{f_i a_i^2},\quad
        a_i>A_d,\quad |S_i/Z(S_i)|>p^{A_d\NN}.
\end{equation}
Indeed, $|Z(S_i)|\le p^{u_i}$, so
\[
 \log_p|S_i/Z(S_i)|>T_d-6u_i\ge A_d\NN>C_*U .
\]
On the other hand $f_i a_i^2=a_i u_i\le a_i\NN$, proving the
dimension bound. Now every slot is covered by a selected factor.
The disjointness of supports leaves no other factor of $C$.
Hence $D=C$. Factors with disjoint supports commute and have
trivial intersections with the products of the others by
faithfulness. We obtain
\begin{equation}\label{eq:index}
         D=\prod_\nu D_\nu\unlhd J,\qquad
           [J:D]\le p^{(c_0+1)d\NN}.
\end{equation}
Within one support the natural modules agree up to duality and field twists. In particular their natural kernels coincide, since a scalar discrepancy in projectively identified representations is a homomorphism from a perfect group. The product is faithful in the joint image. The groups in use are $\SL,\Sp,\SU,\Omega^\pm$ and odd-dimensional $\Omega$ in odd characteristic. The unitary matrix field has twice the degree of the group parameter field. Twists on the underlying additive space are undone by an inverse field automorphism. We keep linear type duals separate. A classical factor other than $\SL$ is called \emph{formed}. Its natural letter is self-dual over $\kk$ via the trace of its nondegenerate polar or sesquilinear form. Linear type letters are not self-dual in this range, as follows from the matrix units below.

Enumerate $J/D$ and work under the preimage of $D$. We call the resulting stage a \emph{natural node}. Two slots in the same support are said to be linked. For a factor with space $X$ use $K,f,a,\du_X=fa$ for its matrix field, field degree, natural dimension and prime dimension. Write $\du_Y$ in the same way. We will also write $u_i=\du_X$ for any occurrence of $X$. The telescoping estimate for repeated uses of \eqref{eq:index} is in Section~\ref{sec:algorithm}. Its single-node estimate alone would be insufficient.

%% file: article/04-marks.tex
\section{Coordinates from local projections}\label{sec:blocks}

We work in the large-image case of Section~\ref{sec:structure}. There are $d$ slots over $\kk$, each the underlying natural module of one factor $D_\nu$, possibly dualized or twisted. Write $T$ for their tensor product over $\kk$ and $Q=N/P$ for the current subquotient after removal of the translation kernel. Put
\begin{equation}\label{eq:hat}
 \wh Q=Q\oplus\kk,\qquad g(z,s)=(L_gz+s c_g,s),\qquad \wh x=(x,1).
\end{equation}
The algorithm uses the action in \eqref{eq:hat} even when computing just one coordinate. There need not be a lift of $c$ to $N$.

\subsection{Local groups and marks}

A block of width $b=4$ in factor $\nu$ has matrix field $K=K_\nu$. In a linear factor it consists of a based $b$-space and a specified direct complement. In a formed factor it consists of $b$ hyperbolic pairs with based halves, and has its orthogonal complement. We use totally singular halves for a quadratic form. The group $G_b=\SL_b(K)$ acts on the first space by $A$ and, where applicable, on the second by
\[
             A^{-T}\quad\text{or}\quad \overline A^{-T}
                 \ \text{in the unitary case}.
\]
It fixes the complement. These matrices preserve the relevant form. For instance, on the quadratic hyperbolic part the form is $x^Ty$, also in characteristic two. On a Hermitian pair the pairing is $\overline x^Ty$. The image lies in the required derived group since $G_b$ is perfect. This includes $\Omega_{2m+1}$ in odd characteristic and both even orthogonal signs. We never mark the anisotropic kernel. In a linear factor we require a simultaneous direct sum with each specified complement containing the other blocks. In a formed factor we require orthogonal supports. Such blocks will be called compatible. They commute on every module.

Choose a matrix $h_b$ on the first half and its order $s$ by
\begin{equation}\label{eq:mark}
 (h_b,s)=
 \begin{cases}
 (\operatorname{diag}(C,\ldots,C),3),\ C=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right),&p=2,\\
 (-I_b,2),&p\ne2.
 \end{cases}
 \qquad
 E_B=1-\frac1s\sum_{\ell=0}^{s-1}h_B^\ell .
\end{equation}
Here $h_B$ is the embedded element. Its determinant on the first half is one, its order is prime to $p$, and it has no fixed vector on either marked half or its dual. It need not act without fixed points on the whole natural module. In particular no such assertion is needed in odd orthogonal dimension. Any prime-to-$p$ order element with these local properties works. For $p=2$ one obtains $E_B=h_B+h_B^2$ and for odd $p$ one obtains $(1-h_B)/2$.

For compatible $\Bcal$ put $E_{\Bcal}=\prod_{B\in\Bcal}E_B$. These are idempotents. A group-algebra idempotent takes a short exact sequence of modules to an exact sequence of vector spaces by taking images. Indeed lift a vector and apply the idempotent to lift its image, and use that it is the identity on its image. Since each $E_B$ has augmentation zero, for $\Bcal\ne\varnothing$ we have
\begin{equation}\label{eq:exact}
 E_{\Bcal}\wh Q=E_{\Bcal}Q=E_{\Bcal}N/E_{\Bcal}P .
\end{equation}
The first equality follows from containment in $Q$ and idempotence. It does not permit dropping the affine term when evaluating $E_{\Bcal}\wh x$.

\begin{lemma}[Loss of degree]\label{lem:loss}
If $j$ compatible blocks are marked, $1\le j\le d$, their product image in \eqref{eq:exact} is an explicit tensor subquotient of degree at most $d-j$ under the product acting on the remaining complements.
\end{lemma}
\begin{proof}
Split each slot into its block parts and complement and distribute the tensor product. Every summand missing a marked block is killed. Every summand that survives uses at least $j$ slots fixed pointwise by the complement group. Expand these fixed slots in bases. The complement group commutes with the projection, so the two spaces in \eqref{eq:exact} are invariant in the resulting direct sum. All their coordinates are obtained by linear algebra. The remaining slots are submodules of the restricted slots over $\kk$.
\end{proof}

\subsection{Joint coordinates}

A full family consists of $d$ ordered compatible blocks $B_1,\ldots,B_d$. Its positions index blocks, not necessarily the original order of the tensor factors. Write $\nu_i$ for the factor of $B_i$, $b_i$ for its width, and $K_i$ for $K_{\nu_i}$ when a block list is in use. Denote the vector read from the source by $z_{\Bcal}=E_{\Bcal}\wh x$.

\begin{lemma}[Coordinates]\label{lem:coords}
On $T$ the full projection selects exactly the direct summands using each block once. Its action on $\wh Q$ is equivariant under all the block groups and independent of the particular admissible marks on the same supports with the same complements. Use $\SL_{b_i}(\kk)$ at each position. Then, over $\kk$, there are computable coordinates
\begin{equation}\label{eq:coords}
 E_{\Bcal}\wh Q \ \cong\
 \bigoplus_{\sigma\in\{+,-\}^d}
 M_{\sigma}\otimes_{\kk}\bigotimes_{j=1}^d\kk^{b_j,\sigma_j}.
\end{equation}
The symbols $+$ and $-$ mean the natural and the contragredient module. The $M_{\sigma}$ are fixed prime-field multiplicity spaces.
\end{lemma}

\begin{proof}
In the surviving summands every block acts on one slot, so that each mark projection acts there as the identity. The other summands are killed. This proves the full-family assertion on $T$, its submodules and their quotients. For the affine extension, changing one mark can be checked after first applying the other $d-1$ marks. The result lies in $Q$ and lifts to a sum of terms with at most one slot left for the changed block. The two last projections therefore agree. Conjugating the marks by the block groups now proves equivariance on $\wh Q$.

On the subgroups over $\kk$, all twists on the underlying coordinates are trivial. Take a prime-field basis in each coefficient field and identify the underlying dual with the matrix-field dual through the trace. A first half has positive sign and a second half has negative sign, with their roles reversed in a dual letter.

For the full $\SL_b(K)$ first untwist each sign over $\kk$, using entrywise conjugation on a unitary second half. For $b\ge4$ the $\kk$-algebra generated on the two signs together is the product of two copies of $\operatorname{Mat}_b(K)$. In fact the transvection $1+t e_{uv}$ minus the identity acts by $D_{uv}(t)=(t e_{uv},-t e_{vu})$ on the two signs, where $e_{uv}$ denotes a matrix unit. For distinct $u,v,w$,
\[
       D_{uv}(t)D_{vw}(1)=(t e_{uw},0),\qquad
       D_{vw}(1)D_{uv}(t)=(0,t e_{wu}).
\]
Multiplication also gives the diagonal units. This calculation separates the two signs, works in characteristic two, and gives the commutant $K$ on each. For a fixed sign string the product algebra is a full matrix algebra over $\kk$, taking the block groups just over $\kk$. The types are simple and distinct. Hence on the full image the submodules and quotients just change multiplicities. This proves \eqref{eq:coords} and permits computing it by intertwining equations and evaluation. No complete reducibility of $Q$ has been used.

\end{proof}

\paragraph{Natural letters.}
The natural modules of all the factors are simple over $\kk$ with commuting field $K$. In linear type this and the distinction between the two signs follow from the matrix units over $K$. In formed type any nonzero vector has nonzero projection onto a block after changing the frame. Indeed the singular vectors span. An anisotropic vector can be made singular by adding a vector in a spare split plane. Here singular means isotropic in unitary type, zero for the quadratic form in orthogonal type, and unrestricted in symplectic type. The block matrix units over $K$ give a whole half of a block, and its translates give all singular vectors by the frame operations below. A commuting endomorphism preserves the first half and acts there by a scalar of $K$. The same scalar acts on every translate, proving the assertion.

A functional on the full image of a section using one sign list, one coordinate at each position and a scalar functional on $M_\sigma$ extends to the full image of the ambient product with the same indices. Indeed lift it across the multiplicity quotient and extend it from the multiplicity subspace. This is the coordinate rule used below.

\paragraph{Frames, transport and complements.}
Two compatible lists of based blocks of the same types and widths are conjugate by the product of the natural groups, provided sufficient unused rank remains. Complete bases in linear type, or extend the isometry by Witt extension \cite{Taylor}. Adjust the determinant in linear or unitary type and the orthogonal component on the unused complement, which has several unused hyperbolic pairs. More explicitly, an isometry of a nondegenerate orthogonal complement has the same determinant and spinor norm, or Dickson invariant, on extension by the identity. On a split plane in odd characteristic reflections realize both spinor classes, and in characteristic two a symmetry at a nonsingular vector has odd Dickson invariant. This gives all required corrections. For a linear based block the basis of the dual support, determined by its projections, is part of the frame.

A pointwise frame stabilizer acts trivially on the full image when all $d$ letters are used. This follows on the ambient tensor and hence on \eqref{eq:exact}. After choosing a coordinate identification on one full frame, transport therefore gives unambiguous coordinates on every other based frame in its orbit. We can also use the transported extensions of the preceding paragraph. Complete pointwise fixation means both the columns and the dual rows in linear type and both paired halves in formed type.

Choosing or fixing $\ell$ vectors or covectors in a factor $X$ costs at most $p^{O(\du_X\ell)}$ in enumeration or index. To put a bounded list on a summand in linear type, choose a largest subspace of the common kernel of the covectors disjoint from the vector span. Choose its complement to contain that span. The removed dimension is at most the sum of the two list sizes. In formed type convert covectors by the form and give the radical of the span independent partners. This removes at most twice the span dimension and leaves a nondegenerate complement, using the polar form and retaining the quadratic refinement in characteristic two. The natural derived group on the complement has index at most four in the pointwise stabilizer of the entire removed frame, by determinant and the orthogonal component invariants. In particular the same index bound applies on fixing the supports of one compatible list. The generators are constructed by Interface~\ref{int:operations}, as detailed in Appendix~\ref{app:operations}. Basis or frame transport can also use the successive point stabilizers on the natural vector domains.

\begin{lemma}[Natural normalizers]\label{lem:normalizer}
For a natural group $S$ above with matrix field $K$ of degree $f$,
the normalizer of $S$ in the prime-field general linear group,
modulo $S$, is solvable of order at most $p^{4f}$.
\end{lemma}
\begin{proof}
Conjugation acts on the commuting field $K$, giving a cyclic
quotient of order at most $f$. In the remaining $K$-linear
normalizer use the determinant in linear type. In formed type,
pulling back the pairing by a normalizing matrix gives another
$S$-invariant pairing of the same sesquilinearity. The commutant
calculation shows that it is a scalar multiple of the original.
In even characteristic orthogonal type the quadratic form has the
same multiplier. Indeed the difference has zero polar form, hence
is the square of an invariant linear functional, necessarily zero.
Thus after taking the multiplier kernel we are in the full isometry
group. Its quotient by $S$ is abelian, of order at most four in
orthogonal type, at most $|K|+1$ in unitary type and one in
symplectic type \cite[Chs.~8--11]{Taylor}. The total index is at
most $f|K|\max(4,|K|+1)\le p^{4f}$.
\end{proof}

%% file: article/05-interpolation.tex
\section{Interpolation on compatible directions}\label{sec:pair-kernel}

\subsection{The joint kernel of the pairings}

Let $k=\kk$. At $r\ge1$ ordered positions use direction spaces $Y_i$ of natural factors from Section~\ref{sec:blocks}, viewed over $k$. A linear factor permits columns and dual rows. A formed factor uses vectors with the same singularity convention as before. Choose coordinates in dual bases or in a Witt decomposition with a hyperbolic basis and an anisotropic remainder. Use diagonal coordinates on that remainder for odd characteristic orthogonal groups. We assume each factor has at least $20(r+1)^3$ available coordinate indices, counting hyperbolic pairs in formed type. The smaller examples in the tests will use ranks computed directly.

Call an unordered pair of positions an edge if both are in one formed factor, or are at opposite sides of the same linear factor. Orient each edge by increasing position. On it let $b_e$ be the pairing, linear in the second variable in unitary type. For linear type use evaluation regardless of the ordering. This gives a $k$-linear contraction
\[
 B_e:\mathcal T=\bigotimes_{i=1}^r Y_i\longrightarrow
        \slot{K_e}\otimes_k\bigotimes_{i\notin e}Y_i,
\]
where $K_e$ is the common matrix field on the edge. The first factor of the target is a fixed label. Call a tuple \emph{legal} if the columns and rows of each linear factor are separately independent over its matrix field, the directions in a formed factor are independent and singular, and all edge pairings vanish. A tensor of a legal tuple can be read by one coordinate on each of $r$ compatible width-four blocks with the appropriate signs. Complete the independent directions and correct the component on the unused complement, as in Section~\ref{sec:blocks}.

\begin{theorem}[Retraction onto the legal span]\label{thm:kernel}
One has
\begin{equation}\label{eq:legal-kernel}
 \mathcal T_0=\Span_k\{x_1\otimes\cdots\otimes x_r:
                  \symbfit x\text{ legal}\}=\bigcap_e\ker B_e .
\end{equation}
There is a linear projection onto this subspace constructed from $r+1$ disjoint batches of auxiliary paired coordinates. Each batch uses at most $\binom r2+2r$ pairs in each factor. The projection of any pure tensor has an expansion in legal tensors using just its directions and the auxiliary coordinates, meaning their span on each side. For fixed $r$ the number of terms is bounded independently of the field and the dimensions. In particular, a multilinear functional vanishes on the legal tuples exactly when it is a sum of functions of one pairing and the other slots, multilinear over $k$ in these arguments.
\end{theorem}
\begin{proof}
Use one fresh pair $e_0,f_0$ for each edge in a batch, distinct even for edges meeting at a vertex. Use a column and its dual row in the indicated order if the factor is linear. Normalize $b_e(e_0,f_0)=1$. The insertion $U_e$ at that edge sends $c\in K_e$ to $e_0\otimes c f_0$, leaving the other positions unchanged. Thus $B_e U_e=1$. A sweep applies $1-U_e B_e$ once per edge, in fixed order. No commutativity is assumed.

Suppose a pure input uses none of the coordinates of this batch. First split any nonsingular vectors into sums of singular ones using one private plane per position. Write $w=(w+u+zf)-u-zf$ with $u,f$ a fresh hyperbolic pair. Take $z=-Q(w)$ in orthogonal type, or solve $z+\bar z=-b(w,w)$ in unitary type. No split is needed for linear or alternating type. At the edge $e$ with current entries $x,y$ put $v=b_e(x,y) f_0$. Its correction is
\begin{equation}\label{eq:edge-correction}
 x\otimes y-e_0\otimes v
    =(x+e_0)\otimes(y-v)+x\otimes v-e_0\otimes y .
\end{equation}
The two new entries in each term are perpendicular. They remain singular when required, and every earlier perpendicularity is retained by freshness. Drop zero terms. At the end give each slot an independent additional coordinate $a_i$ on a fresh singular line and write $w_i=(w_i+a_i)-a_i$. All resulting nonzero terms are legal. This proves the assertion for one initially unused batch.

Use $r+1$ mutually compatible batches and take the ordered composition $\mathcal P$ of the sweeps. For the proof, expand each initial vector by its projections on the batches and on their common complement. Every pure term misses at least one batch, and earlier sweeps cannot insert a coordinate in that missing batch. At its turn, the preceding argument applies to every current term. All later sweeps fix the legal span. The entire expansion stays in the span of the original inputs and auxiliary spaces. Its branching is bounded in terms of $r$ only, since even a sweep on an occupied batch can be applied by the two terms on the left of \eqref{eq:edge-correction}.

Each operation fixes the intersection of the kernels pointwise and the legal span lies in that intersection. This gives \eqref{eq:legal-kernel} and $\mathcal P^2=\mathcal P$. The last assertion follows by dualizing the joint contraction map. Its kernel and the quotient of the dual word by the annihilator are intrinsic. No claim of equivariance is made for the projection.
\end{proof}

One sweep without a freshness hypothesis can fail. In the three linear directions column, row, column, assign indices 1 and 2 to the edges $(1,2)$ and $(2,3)$ respectively. For $e_2\otimes e_3^*\otimes e_3$ the first correction does nothing. The second subtracts $e_2\otimes e_2^*\otimes e_2$, reintroducing a nonzero first contraction.

A paired support means a subspace with a specified complement in linear type, including the corresponding dual subspace, or a nondegenerate summand in formed type. We count its dimension over the matrix field. A fresh plane in linear type means a fresh coordinate and its dual. At the two ends of an edge write $b$ for the pairing with the convention above. A bar denotes the field involution in unitary type and the identity elsewhere.

\subsection{Partial functions of directions}

Take $s$ direction spaces $Y_i$ as in Section~\ref{sec:pair-kernel}, $2\le s\le d$. Use any subset of the pairing edges. A tuple is admissible for this subset if all directions are singular when required, independent within each side of each linear factor and within each formed factor, and satisfy the indicated pairings. For the full set of edges these are the legal tuples. Let $C$ be any $k$-space. Say that a function to $C$ on admissible tuples respects one-variable relations if, fixing the other positions, every $k$-linear relation among the admissible inputs at one position holds among the values. Equivalently it extends linearly in that position to their span with the other entries fixed. This property uses all such relations, including ones whose terms need not be mutually perpendicular.

\begin{theorem}[Interpolation on legal tuples]\label{thm:interpolate-all}
Under the stated dimension assumptions every function on the legal tuples respecting one-variable relations is the restriction of a $k$-multilinear function on the full direction spaces. It gives a unique linear function on the joint kernel in \eqref{eq:legal-kernel}.
\end{theorem}

\begin{lemma}[Removing one edge]\label{lem:remove-edge}
Suppose the function respects one-variable relations for some set of edges. Work on smaller paired supports with at least $20(s+1)$ split indices in each factor, reserving two fresh planes outside these supports in the factor of a selected edge. On the smaller supports one can remove this edge, extending the function with the same one-variable property.
\end{lemma}
\begin{proof}
Denote the two entries by $x,y$, suppress the other entries and write $F$ for the given function. On the two reserved planes choose $e,f$ and $u,v$ in the respective directions with $b(e,f)=b(u,v)=1$. For a tuple allowed after removal, put $t=-b(x,y)$. Use the two functions
\begin{align}
 H(x,y)&=F(x+e,y+t f)-F(x,t f)-F(e,y),\label{eq:first-fill}\\
 H'(x,y)&=F(x+\bar t u,y+v)-F(\bar t u,y)-F(x,v).\label{eq:second-fill}
\end{align}
Terms with a zero entry are assigned zero. All other terms are admissible in the original problem. The two adjusted entries have pairing zero, every inserted direction is perpendicular to the old supports and the added coordinates preserve independence. All required singularities hold. When $t=0$ both expressions give $F(x,y)$. In any position other than these two, each expression respects one-variable relations since $t$ is fixed. The first respects them in $y$, and the second in $x$, since each moving input on the right is a $k$-linear function of the variable.

For fixed other entries the difference $H-H'$ is just
\begin{equation}\label{eq:edge-defect}
        D(t)=F(e+\bar t u,t f-v)-F(\bar t u,t f)+F(e,v) .
\end{equation}
Indeed subtract the values with first entry $x+e+\bar t u$ and second entries $y+t f$ and $y+v$. One way to expand uses $x+e,\bar t u$ in the first value and $x+\bar t u,e$ in the second. The other way takes the difference of the second entries first, then splits the first entry as $x,e+\bar t u$. Each split applies the one-variable property on admissible arguments, giving \eqref{eq:edge-defect} after cancellation. In particular $D(0)=0$.

To prove additivity of $D$, prescribe $t_1,t_2\in K$ and choose $x_1,x_2,y_1,y_2$ in spare coordinates of the smaller supports with $b(x_i,y_j)=-\delta_{ij}t_i$. Take $x_i$ to be two first directions, and $y_i$ to be $-t_i$ times the partners plus two more private second directions. They can all be taken perpendicular to the other entries. Each of the nine choices in
\[
       \{x_1,x_2,x_1+x_2\}\ \times\ \{y_1,y_2,y_1+y_2\}
\]
is admissible after removal. Apply the additive difference in $x$ and in $y$ to $H-H'$. It vanishes on $H$ by the second variable and on $H'$ by the first. On $D$ the result is $D(t_1+t_2)-D(t_1)-D(t_2)$ since the off-diagonal pairings are zero. Thus $D$ is $k$-linear. Equation~\eqref{eq:edge-defect} now shows that $H$ respects the relations in $x$ as well. This is the required extension.
\end{proof}

\begin{lemma}[Free directions]\label{lem:no-edge}
With no pairing edges and at least $20(s+1)$ split indices in each factor, the one-variable property implies multilinear extension.
\end{lemma}
\begin{proof}
Free one position at a time, removing the singularity and independence requirements for that position and omitting it from subsequent independence conditions. For fixed remaining entries, the allowed directions at the next position span its whole space over $k$. More precisely, every vector is a sum of at most three scalar multiples over $k$ of allowed directions. In linear type use a fresh coordinate and a difference. In formed type for a vector $w$ take a spare plane perpendicular to $w$ and to the excluded span, disjoint from the span of all those vectors. Write $w=(w+e+cf)-e-cf$ and omit a zero term. Use $c=-Q(w)$ in orthogonal type, the trace equation in unitary type and $c=0$ in alternating type. The same spanning assertion holds even after imposing avoidance of the span of seven more arbitrary vectors.

The extension in this position is unique and linear. Check that it preserves the one-variable property for a second position. All relations in that second variable are generated by relations with at most seven terms. Indeed express successive partial sums of any relation using at most three terms as above, using the empty expression for zero at both ends. Subtract consecutive expressions and the corresponding original summand. For any one of these short relations, the asserted identity after extension is linear in the newly freed position. It holds at every allowed direction there outside the span of the fixed remaining entries and the at most seven vectors involved, on the relevant side. Such directions span. For positions already freed, linearity also persists since admissibility at the new position is independent of them. Iterating proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:interpolate-all}]
First take paired supports of dimension at most $4(s+1)^3$ in each factor. The complement has at least $16(s+1)^3$ split indices, by intersecting a split half with the imposed orthogonals in formed type. Enlarge the supports to include $20(s+1)$ split indices and reserve two further planes per edge outside. Starting on the largest spaces, successively use Lemma~\ref{lem:remove-edge} on the remaining spaces, taking off the two used planes at each step. Lemma~\ref{lem:no-edge} gives a multilinear function on the initial small supports. Thus \emph{all} linear relations of legal tensors there, of any length, hold for the original values.

To pass to the full spaces, use the fixed retraction $\mathcal P$ from Theorem~\ref{thm:kernel}. Given a pure tensor, expand its image by the specified procedure into legal terms, and evaluate those terms by the given function. All the terms lie in the directions of the input and the fixed auxiliary spaces. To verify a sum in one input, take a common paired support containing the auxiliary spaces and both lists of directions. In each factor this costs at most
\[
                 2(s+1)\left(\binom s2+2s\right)+8s \le 4(s+1)^3
\]
dimensions, by paired or nondegenerate completion. Since $\mathcal P$ is linear, the three expansions satisfy a linear relation there, so their values do too. The same argument applies to a scalar and to matching an original legal value, since $\mathcal P$ fixes the legal span. We have a multilinear extension globally. The uniqueness statement on the joint kernel follows by Theorem~\ref{thm:kernel}.
\end{proof}

\subsection{Verifying the one-variable property at an affine point}

At a natural node order all $d$ block positions by factor, with the required multiplicities. At a reference system use $\SL_4(k)$ on each axis. For each sign list retain coordinate one in every axis and the whole multiplicity space $C$ in that type. Other coordinate choices can be read by changing the bases by signed permutations of determinant one. Use the transported coordinate rule of Section~\ref{sec:blocks}. For a based block the direction at a coordinate is the literal coordinate functional. In linear type this is a row for a positive sign and a column for a negative sign. In formed type take the singular partner with the appropriate normalization for reading that coordinate. Any sign or conjugation in passing through the pairing is a fixed $k$-linear operation. Put $\mathcal T=\bigotimes_i Y_i$ in each type, with $Y_i$ these direction spaces over $k$.

\begin{proposition}[Affine full readings]\label{prop:top-functional}
The complete full readings define a $D$-linear map
\[
     \wh Q\longrightarrow
      \bigoplus_{\text{sign lists}}\Hom_k(\mathcal T_0,C),
      \qquad \mathcal T_0=\bigcap_e\ker B_e .
\]
Here the kernel intersection is taken separately in each type. The kernel of this map consists exactly of the vectors killed by all full systems of small marks. The right side is a section of a sum of words of degree $d$ with fixed labels. Its dimension is polynomial in $\NN$ for fixed $d$ at a single product. All the maps can be found within the local time bound.
\end{proposition}
\begin{proof}
Fix a sign list, a scalar coordinate and $\wh z\in\wh Q$. Hold
one based block $B_j$ fixed. By \eqref{eq:exact} we can choose
\emph{once} a lift $n_j\in E_{B_j}N$ of $E_{B_j}\wh z$. With
$\widetilde\rho_{\Bcal}$ the transported ambient coordinate of
Section~\ref{sec:blocks}, the reading for any completion $\Bcal$ is
\[
             \widetilde\rho_{\Bcal}
                \left(\Big(\prod_{i\ne j} E_{B_i}\Big)n_j\right).
\]
A different lift changes the argument by a vector in $E_{\Bcal}P$,
which the coordinate kills. Expand $n_j$ into pure
tensors. Each surviving assignment uses each block once. The
coefficients on the multiplicities are fixed by transport, and the
remaining letters are evaluated at their prescribed directions,
possibly with field conjugation. Thus with $B_j$ fixed the reading
depends only on the remaining directions and is $k$-multilinear in
them on the complement. The same reasoning with all but one block
fixed gives a linear function on their common complement.

Given two completions, keep one distinguished position $j$. We shall connect their blocks $B_j,B_j'$ to a third $B_j''$ at this position, retaining the same directions throughout. Complete the direction at $j$ to $B_j''$ with all other directions on its complement and with its additional frame vectors independent modulo the sum of the two old supports and all the directions. In linear type do this on both sides. First take any completion, then add to each additional vector a private singular tag perpendicular to all previous data and to all other tags, independent modulo the previous data. They preserve all pairings and quadratic values and give the indicated independence. In linear type take tags on disjoint new indices for the two sides. These operations require only $O(d)$ spare indices.

Choose a position $i\ne j$. There is a common block at $i$ for $B_j$ and $B_j''$, with all the other directions on its complement. To see this, its direction is perpendicular to the two supports and all the other prescribed directions when a pairing is required. On its own side it is outside the span of those data. This was true for $B_j$ alone by the original completion and remains true by the independence just ensured. Give it a partner annihilating the imposed data and pairing to one. Make the partner singular where necessary by adding a multiple of the prescribed direction. Complete by fresh pairs. For different factors the conditions on the other factors are vacuous. Each pair of blocks at $i,j$ can then be completed separately using the remaining directions in its complement. Keeping $j$, then $i$, then $j$ fixed gives equality of the readings. Use the same argument with $B_j'$ and $B_j''$. Thus the value is a function of the legal tuple alone.

It remains to allow simultaneous variations at one position $i$. Fix all other directions. Let $W\le Y_i$ be the subspace satisfying the pairings with them, and $L\le W$ the span of the other directions on the same side, using all the other directions of the same factor in formed type. Each completion of the other blocks gives a linear function on its test complement $R\le W$ disjoint from $L$. Two such functions agree on the intersection of their complements. They agree on singular vectors there by the preceding result, and these span even over $k$. In formed type the intersection has bounded codimension, so for each vector the three-term split on a spare perpendicular plane works here too. The intersection need not itself be nondegenerate.

Every subspace of $W$ of dimension at most two disjoint from $L$ lies in such a complement. Complete the other prescribed directions, imposing perpendicularity to this subspace. The required partners exist since the directions on the relevant side remain independent modulo that subspace. In formed type choose the partners with the indicated pairings by nondegeneracy, and adjust the Gram and quadratic data by the original totally singular directions. In linear type complete the columns against their prescribed duals, or transpose, including the test subspace among the independent data that the chosen partners annihilate. Finish by fresh split coordinates.

We thus have a consistent function $h$ on the vectors of $W$ outside $L$, including nonsingular vectors there, additive on pairs independent modulo $L$. It extends linearly across $L$. For $x,y,x+y$ outside $L$ use $w$ fresh modulo $L+Kx+Ky$ and compare $h(x+y)+h(w)$ with $h(x)+h(y+w)$ to obtain additivity. For $z\in L$, the increment $h(x+z)-h(x)$ is independent of $x$ outside $L$, by comparing $h(x+z)+h(y)$ and $h(x)+h(y+z)$ first for $x,y$ independent modulo $L$ and then using a fresh direction. These increments define the values on $L$, compose additively and give $h(x)+h(-x+z)=h(z)$. This proves the one-variable property.

Apply Theorem~\ref{thm:interpolate-all}. The resulting linear functions on $\mathcal T_0$ are intrinsic, and transport of the frames gives covariance under $D$. All evaluations are linear in $\wh z$ by the actual affine extension matrices. The kernel assertion follows by varying the sign lists and the axis coordinates. The right side is the dual of an invariant subspace tensored with a fixed label, in each type. Use \eqref{eq:legal-kernel}, a basis obtained by elimination on the list of legal tuples and completed frames to compute the values and maps. Each multiplicity at a full image has dimension at most that of the single ambient product. Each list of $d$ blocks has only boundedly many vectors and covectors at fixed $d$, so constructing the maps costs $p^{O_d(\NN)}\poly_d(\size_{\rm cur})$.

There is also a construction using a single orbit. Fix a sign list
and a multiplicity functional. Take one legal pure tensor $t$ and
its scalar reading $\rho_t$ as a row on $\wh Q$. Generate the
submodule of $\mathcal T\oplus\wh Q^*$ spanned by $(t,\rho_t)$
under $D$.

Here is the transitivity needed for its first projection. Work in
one factor with $r_X\le d$ entries. In linear type, extend the
independent columns inside the common kernel of the independent
rows, then choose vectors dual to the rows. Mapping these adapted
bases matches both lists. There is an unused basis vector in the
common kernel on which to correct the determinant. In symplectic,
unitary and orthogonal type the ordered entries span a totally
isotropic or totally singular space. Witt extension matches the
lists \cite[Chs.~7--11]{Taylor}. The Witt index is at least
$\lfloor a/2\rfloor-1>r_X$ by \eqref{eq:natural}. After adjoining
partners to the target entries a spare hyperbolic plane remains.
No correction is needed in symplectic type. In unitary type the plane
realizes every norm-one determinant by
$\operatorname{diag}(z,\bar z^{-1})$, since the kernel of
$z\mapsto z/\bar z$ is the multiplicative group of the fixed field.
In odd characteristic
orthogonal type reflections in the plane realize both spinor classes
with determinant $-1$, and their products supply the determinant-one
corrections. In characteristic two a symmetry in a nonsingular vector
corrects the Dickson invariant. Each correction fixes the target
entries. In particular we never ask $\Omega^+_{2m}$ to interchange
the two families of maximal totally singular $m$-spaces.

The factors act independently, so the first projection spans
$\mathcal T_0$ by \eqref{eq:legal-kernel}. If a linear combination
of the orbit pairs has zero first coordinate, evaluating its second
coordinate on any $\wh z$ gives zero by the interpolation just
proved. The projection is therefore injective as well. This graph
computes the readings by linear algebra from reference frames and
generators alone.
\end{proof}

%% file: article/06-retention.tex
\section{A surviving large natural section}\label{sec:transition}

Fix a degree and follow a chain of single comparisons. Each restriction uses a subgroup and replaces each slot by a section at the same position. We only follow calls of this degree. Between two consecutive natural nodes there is thus a subgroup $M\le D$ and a surjection $\pi:M\twoheadrightarrow D'$ to the next natural product. Indeed take the image on the old slots of the group at the new node. Every new slot is a section of the corresponding old slot on that subgroup, and elements trivial on all old slots remain trivial on every section. This observation applies also when other equations have been solved between the two nodes and when a source and target have been interchanged. All positions still refer to the original ordered product.

\begin{lemma}[Retention of a large section]\label{lem:retain}
If $u_i'>u_i/2$, then $f_i\mid f_i'$. If the old natural letter was self-dual over $\kk$, the new one is self-dual as well. If two positions were linked, and each retains more than half of its dimension, they remain linked.
\end{lemma}
\begin{proof}
The new natural letter is simple over $\kk$ with commutant $K_i'$ by Section~\ref{sec:blocks}. It remains so on pullback to $M$. As a composition factor of the restricted old letter it occurs once. There is a section of this type preserved by all module endomorphisms. Sum all submodules with no constituent of this type, calling the sum $B$. Sums preserve that property by exactness. The socle of the quotient by $B$ is a single copy of the specified type. Indeed any other simple submodule would lift to a larger submodule with no such constituent. Multiplicity one gives the assertion. Both the sum and the socle are preserved by all endomorphisms. In particular the old commutant field acts unitally on this copy, giving a field embedding into $K_i'$.

Duality permutes composition factors. A self-dual module with a constituent of dimension greater than half has that constituent self-dual. The two old linked letters are isomorphic or dual over $\kk$ and have the same dimension. Their large retained constituents must coincide up to duality by the same dimension argument. Distinct factors of $D'$ act independently, so this forces the new link.
\end{proof}

\begin{definition}[Progress at $X$]\label{def:progress}
Choose a natural factor $X$ of $D$. An interval to the next natural node pays for a frame choice at $X$ if at least one of the following holds.
\begin{enumerate}
\item $\sum_{i=1}^d(u_i-u_i')\ge\delta\du_X$.
\item A position of $X$ becomes linked to a position outside its old support.
\item A position of $X$ changes from a non-self-dual to a self-dual letter over $\kk$.
\end{enumerate}
Call an interval with none of these events \emph{unpaid at $X$}. The distinction is used for analysis only.
\end{definition}

On an unpaid interval every old occurrence of $X$ has the same new factor $D'_X$ by Lemma~\ref{lem:retain}. It occurs nowhere else. Write $K',f',a'$ for its parameters. Its natural prime dimension $u'=f'a'$ is greater than $(1-\delta)\du_X$. Linear type remains linear type and formed type remains formed type. Only the latter distinction will be needed.

\begin{lemma}[Isolating the action]\label{lem:isolate}
On an unpaid interval at $X$ there is a perfect subgroup $L\le M$ acting identically on every old factor other than $X$ and mapping onto $D'_X$ with a $p$-group kernel. On the old $X$ there is an $L$-flag
\[
                    0\le B_1\le B_2\le X
\]
whose middle section is the new natural letter (up to duality) and whose outer sections are trivial.
\end{lemma}
\begin{proof}
Take the inverse image of just $D'_X$ under $\pi$. For each slot choose a two-step flag realizing its new section. Include both discarded sections of each slot in a direct sum $R$. Its prime dimension is less than $\delta\du_X$. The kernel of the action on $R$ still maps onto $D'_X$. Otherwise its image is a proper normal subgroup of a quasisimple group and is central. The simple central quotient of $D'_X$ would then be a quotient of a subgroup of $\GL(R)$.

Here is an elementary size obstruction for this last possibility. Every element of $\GL_m(p)$ has order at most $p^{2m}$. Its semisimple part has order at most the product of $p^s-1$ over the distinct irreducible factors of degrees $s$, and its unipotent part has order at most $p^{\lceil\log_p m\rceil}$ for $m>0$. For $m=0$ the assertion is immediate. In $D'_X$ use $\SL_j(K')$ on a block with $j\ge a'/3$. Multiplication by a generator of the norm-one subgroup from the degree-$j$ extension has determinant one and order $(|K'|^j-1)/(|K'|-1)$. The kernel in the projective quotient is contained in the center of this block group, of order at most $|K'|-1$. Thus the quotient contains an element of order greater than $|K'|^{j-2}>p^{u'/4}$. A lift to the group on $R$ is impossible.

Take the terminal derived subgroup of the kernel on $R$. It is perfect and still surjects, since $D'_X$ is perfect. In every old position outside $X$ its image acts trivially on the entire flag's associated graded, hence is a $p$-group. A perfect group has trivial image there. In the kernel of the map to $D'_X$ this argument gives a $p$-group on the joint flags. The joint old action is faithful. This proves the assertions, using a representative old $X$ position and taking the dual flag if necessary.
\end{proof}

The next lemma gives an actual direct summand even when the flag in Lemma~\ref{lem:isolate} is nonsplit. It gives a large natural action there with a bounded number of copies.

\begin{lemma}[A large summand from a semisimple element]\label{lem:pure}
On an unpaid interval there is $t_0\in L$ of order prime to $p$ with
\[
           X=Z\oplus C,\qquad Z=\im(t_0-1),\quad C=\ker(t_0-1),
           \qquad \dim_{\kk} C\le \delta\du_X+4f'\le 2\delta\du_X .
\]
Both summands are $K$-spaces and in formed type the sum is orthogonal and nondegenerate. Projection through the flag identifies $Z$ with the moved part of the image $t$ of $t_0$ on the new letter. The following hold.
\begin{enumerate}
\item Any represented unital algebra of $\kk$-endomorphisms of $X$ containing $K$ and commuting with $L$ has a field quotient into $K'$ whose kernel annihilates $Z$.
\item There is a subgroup of $L$ acting trivially on $C$ and acting on $Z$, over $\kk$, as a diagonal copy of $\SL_b(K')$ on at most four copies of its natural module $V=(K')^b$ and its dual, with $b\ge a'/5$. Field twists are removed over $\kk$. On each of $Z,Z^*$ the action of $K$ preserves the subspace obtained by using any common $K'$-subspace of $V$ at all natural copies and any common $K'$-subspace of $V^*$ at all dual copies.
\end{enumerate}
\end{lemma}
\begin{proof}
In linear type take $2b$ coordinates, the largest even number at most $a'$. In formed type take $2b$ hyperbolic pairs, the largest even number not exceeding the Witt index. The residual dimension is at most four. For odd $p$ take $-1$ on the chosen first space and its paired space when present. For $p=2$ split the first space into two $b$-spaces and act by the order-three matrix of \eqref{eq:mark} on this pair of copies, tensored with $I_b$. Use the required paired action. The element $t$ obtained has no fixed point on the chosen part and is the identity elsewhere. Its centralizer contains $\SL_b(K')$ acting equally on the two first copies and with the corresponding dual actions on the paired copies. These constructions work on a dual letter as well.

Lift $t$ to $L$ and take a power eliminating its $p$-part and preserving its image. This gives $t_0$ of the same order as $t$. The idempotent for the nonfixed part is exact on the flag, and has zero image on both outer sections. Thus $Z\le B_2$, and $Z\to B_2/B_1$ maps isomorphically to the moved part. The dimension bound follows from $a'>A_d$. Since the old action is $K$-linear both summands are $K$-spaces. For an invariant pairing the fixed and moved spaces of a semisimple isometry are orthogonal, proving the formed assertion.

To see the algebra assertion without assuming that arbitrary endomorphisms preserve the given flag, put $Y=[L,X]=\sum_{l\in L}(l-1)X$. Then $Z\le Y\le B_2$, and $Y$ surjects on the middle simple. Its kernel there is $Y\cap B_1=Y\cap X^L$, since the middle simple has no fixed vectors. This quotient of $Y$ is preserved by all commuting endomorphisms. They act on it through $K'$, and any such endomorphism acting as zero on the quotient kills $Z$, because it preserves $Z$ and the projection is injective there. A unital subalgebra of $K'$ is a field.

Finally $C_L(t_0)$ maps onto $C_{D'_X}(t)$. Indeed conjugating $t_0$ by a lift of a centralizing element gives another complement generator over $t$ in the preimage of $\langle t\rangle$. The kernel is a normal $p$-group. To see conjugacy directly, induct on the size of that kernel. For a nontrivial kernel take the elementary abelian subgroup of its central elements of order dividing $p$, which is nontrivial and characteristic. Apply induction modulo this subgroup. The two generators can then be written $s$ and $vs$ with $v$ in this additive subgroup. If $m$ is their common order, then $\sum_{j=0}^{m-1}s^j v=0$ for the conjugation action. Averaging over the cyclic group gives $\ker\sum s^j=\im(1-s)$ because $p\nmid m$. Thus $v=w-sw$ and conjugation by $w$ identifies the generators. In particular the conjugator always lies in the original kernel. In the centralizer take the inverse image of the displayed $\SL_b(K')$ and its terminal derived subgroup. It still surjects onto this perfect group. Its action on $C$ has trivial graded action, since the fixed space on the middle flag section is exactly the unused part. It therefore acts trivially on $C$. On $Z$ it acts through the indicated faithful copy. The matrix units for $\SL_b(K')$ on the two signs show that its commuting algebra acts on the copies of each sign by matrices over $K'$. In particular the old scalars preserve the indicated common subspaces, on the dual space also.
\end{proof}

%% file: article/07-field.tex
\section{A comparison two degrees lower}\label{sec:values}

\subsection{Selecting the three positions}

Order the \emph{factors} by decreasing prime dimension. We designate two output positions 1 and 2, and one position 3 for contraction. We may choose the order of the block positions when starting Proposition~\ref{prop:top-functional}. The following cases are exhaustive.

\begin{enumerate}
\item If the largest factor occurs at least twice, take it as $X$ and use two of its positions for the outputs. If it occurs at least three times take another for contraction, otherwise take any third position. The budget for the coordinate choices is $O_d(\du_X)$ in base-$p$ logarithm.
\item If the largest factor occurs once and the second factor occurs at least three times, take three positions of the latter as the outputs and contraction. This is the repeated case again, with this second factor for $X$ and the same budget. There is at most one position larger than $X$, and here $d\ge4$.
\item In the remaining case use one position each of the two largest factors $X_1,X_2$ as outputs. If $X_2$ occurs twice contract its other occurrence. Otherwise contract any third position. The budget is $O_d(\du_{X_2})$. After contraction each output factor occurs exactly once, and this case requires no field test.
\end{enumerate}

In the first two cases all repeated factors have prime dimension at most $\du_X$. In the third they have prime dimension at most $\du_{X_2}$. The contracted position always fits the budget. If there is just one factor we are in the first case.

Only the repeated case needs the rest of this section. Call a position affordable if its prime dimension is at most $\du_X$. Any two positions at $X$ can be left free. For the remaining $r=d-2$ occupied positions at least one is affordable, since $d\ge4$ and at most one position is larger than $X$.

\subsection{Operators intrinsic up to one scalar}

Use the full functions $F$ of Proposition~\ref{prop:top-functional} evaluated at $\wh x$, taking scalar coordinates in their fixed multiplicity spaces. For each of them choose any ordered pair of distinct free positions at $X$. Let $\tau$ be a legal tuple in the occupied positions. In $X$ choose a paired support of matrix dimension at most $2r$ containing all the directions of $\tau$ at this factor, on their respective sides. This is possible by the complement construction of Section~\ref{sec:blocks}. Include the support and its projection, the tuple, the pair and the scalar coordinate label in an index $v$. At $X$ let $P_v$ project to the complement of this support.

The restriction to legal pairs in the complement, with $\tau$ inserted, has a $k$-bilinear extension by Section~\ref{sec:pair-kernel}. Its ambiguity is the annihilator of the span of legal pairs. By Theorem~\ref{thm:kernel} this is zero for two directions on the same linear side and consists exactly of $\Tr_{K/k}(\lambda b)$ with $\lambda\in K$ when the free positions form an edge. Every $k$-functional on $K$ has this form on the pairing value. Using trace, identify the resulting bilinear form with the following matrix $A_v$ on the complement, extended by zero via the projections.
\begin{itemize}
\item On an edge it is an endomorphism of the additive space of $X$, determined modulo $K P_v$. In linear type write the row first, so the form on a row $w$ and column $z$ is $\Tr_{K/k}(w A_v z)$. In formed type choose the orientation linear in the second argument and use $\Tr_{K/k} b(w,A_v z)$.
\item Without an edge it is a map $X\to X^*$ or $X^*\to X$ over $k$, with the dual understood through trace. Include both orders of the free positions.
\end{itemize}
These operators need not be $K$-linear. The computations use just linear extension of a functional on a subspace. Upon replacing $\wh x$ by $g\wh x$ and $v$ by $gv$, $P_v$ is transported by conjugation. The first kind of operator becomes $g_X A_v g_X^{-1}$ up to the indicated ambiguity. The second is transported by its two actual actions.

\subsection{Local tests and the cost of failure}

For each factor choose a paired support of matrix dimension at most
\[
                               l=100(d+1)^3 .
\]
Call the collection $\mathcal C$. Include every index whose occupied directions and auxiliary paired support at $X$ are inside the collection, including both sides whenever applicable. Test simultaneously all signs, labels and choices of the two positions.

For the second kind, require that the sum of images for each fixed output side have prime dimension at most $\beta\du_X$. For the first kind, write $\mathcal I$ for the set of all indices of that kind, over all collections. On the subset $I$ inside this one collection form the unital $k$-algebra
\[
                B_I=\operatorname{alg}_k(K,A_v,P_v:v\in I)
                              \ \le\ \End_k X .
\]
The scalar field $K$ need not be central. The algebra is independent of the representatives chosen for $A_v$. Require a field quotient $\phi_I:B_I\to F_I$ such that
\begin{equation}\label{eq:ann}
  X_I=\{x\in X:bx=0\text{ for all } b\in\ker\phi_I\},
             \qquad \dim_k X_I\ge(1-\beta)\du_X .
\end{equation}
Compute $B_I$ by span closure. For each nonzero $w\in X$ test the kernel of $b\mapsto bw$ for being a two-sided ideal with field quotient and the required annihilator. The quotient has prime dimension at most $\du_X$, so even listing all of it to test commutativity and invertibility is permitted. Any nonzero $w$ in the required annihilator realizes exactly the desired kernel. There are only $O_d(1)$ vectors and covectors in the bases of a collection and in a single index, so the total time for the tests is $p^{O_d(\NN)}\poly_d(\size_{\rm cur})$. Use both points.

\begin{proposition}[A failed local test]\label{prop:fail}
A failed test on one point gives a necessary comparison of degree $d-1$ after an enumeration of index $p^{O_d(\du_X)}$. In each nonempty result the interval to the next natural node pays at $X$.
\end{proposition}
\begin{proof}
Use the failing point as source. Fix the affordable parts of $\mathcal C$ pointwise on both sides in linear type and on the whole indicated support in formed type. In each coset pull back the target. For every affordable occupied position $i$ of each index and its direction $w$, use the function
\[
     z\longmapsto F(w,z)\quad\text{on}\quad
     \left\{z\in\bigotimes_{j\ne i}Y_j:
                w\otimes z\in\mathcal T_0\right\}
\]
with the slots restored to their order. This subspace is stable in the fixing subgroup, so the functional lies in an explicit quotient of a dual word of length $d-1$. Compare all these functions at once as a direct sum. The enumeration bound follows from the number and dimensions of the affordable vectors fixed. This uses no lift of the translations.

Use the complete solution coset of this necessary comparison for a verification of the full equation. If an interval to the next natural node were unpaid, the perfect group $L$ of Lemma~\ref{lem:isolate} would fix these functions. It fixes the remaining occupied directions as well, because any unaffordable position belongs to another factor. It fixes $P_v$. Thus it intertwines each operator of the second kind, and commutes with each endomorphism modulo $K P_v$. The scalar discrepancy is a homomorphism to the additive group of $K$ and vanishes by perfection.

Lemma~\ref{lem:pure} now gives \eqref{eq:ann}, since $2\delta<\beta$. For the second kind the nontrivial simple constituents at the two linear sides are distinct, one on each side. Thus each image has only trivial constituents for $L$, and so does a sum of such images, being a quotient of their direct sum. That sum has dimension at most $\du_X-u'<\delta\du_X$ by Lemma~\ref{lem:isolate}. Neither failure was possible.
\end{proof}

\subsection{Comparing the common field data}

Assume that all tests succeed. Any set of indices inside one collection inherits a field quotient as above by restriction to the image. Any three indices of the first kind fit in one collection, by completion of the sum of their prescribed data. We give the compatible quotient argument of \cite[Lem.~E.14]{QZ} for this situation.

\begin{lemma}[Common field]\label{lem:glue}
The kernel in \eqref{eq:ann} is unique. The fields $F_I$ admit compatible embeddings over $K$ into one field $E$, unique up to a common $K$-Frobenius. The field can be chosen and constructed with
\[
        h=[E:K]=\operatorname{lcm}_{v\in\mathcal I}[F_{\{v\}}:K],
        \qquad h\mid\operatorname{lcm}(1,\ldots,a),\qquad h\le 2^{4a}.
\]
For the empty index set take $E=K$. With these embeddings, $\phi_I(P_v)=1$ for $v\in I$. For $B\in B_I$,
\begin{equation}\label{eq:fieldrank}
 \phi_I(B)=0\ \Longrightarrow\ \rankp B\le\beta\du_X,\qquad
 \phi_I(B)\ne0\ \Longrightarrow\ \rankp B\ge(1-\beta)\du_X .
\end{equation}
\end{lemma}
\begin{proof}
The scalar field embeds by unitality, and $X_I$ is a vector space for the image field. This gives the two rank estimates and bounds $[F_I:K]$ by $a$. They force uniqueness and $\ker\phi_J\cap B_I=\ker\phi_I$ for $I\subset J$. Thus the quotients have consistent inclusions. The idempotent $P_v$ has rank at least $(a-8d)f$ and hence maps to one. Each quotient is generated over $K$ by the singleton images, so its degree is the least common multiple of theirs.

To spell out the gluing, write $e_v=[F_{\{v\}}:K]$ and choose initial embeddings into a field of the stated degree. Each singleton generates the unique subfield of its order. A pair quotient specifies a relative Frobenius adjustment $d_{vw}$ modulo $\gcd(e_v,e_w)$ between the initial embeddings. Use the convention that desired shifts satisfy $z_v-z_w=d_{vw}$ modulo that greatest common divisor. A triple gives $d_{vw}+d_{wu}=d_{vu}$ modulo $\gcd(e_v,e_w,e_u)$. At a prime $\ell$ choose an index $w$ with largest $\ell$-part of $e_w$, set its shift to zero at that prime, and impose $z_v=d_{vw}$ modulo the $\ell$-part of $e_v$. The triple relation gives all pair conditions. Combine primes by the Chinese remainder theorem. In any tuple the adjusted singleton embeddings extend to its field, since relative to any tuple embedding the desired exponents now agree on every pairwise intersection and hence have a common lift. Two systems of choices differ by one exponent modulo the common degree, by the same argument.

Write $\Lambda(t)=\operatorname{lcm}(1,\ldots,t)$. Every prime
power in $(m,2m]$ contributes one factor of its prime to
$\Lambda(2m)/\Lambda(m)$. There is at most one such power per
prime. Its contribution occurs in $\binom{2m}{m}$ by the factorial
valuations. Thus $\Lambda(2m)\le 2^{2m}\Lambda(m)$.
Iterating up to the least power of two at least $a$ gives
$\Lambda(a)\le 2^{4a}$.

For clarity, factor the integers $e_v\le a$ by trial division.
For each prime dividing $h$, its largest power $t$ in $h$ divides
some $e_v$, hence $t\le a$. Construct an extension of $K$ of
degree $t$ by testing monic polynomials, even trying all possible
proper monic divisors up to degree $\lfloor t/2\rfloor$.
The degrees are pairwise coprime, so the tensor product of the
resulting fields over $K$ is a field of degree $h$.
In this model of $E$ solve the fixed-space equations for
$z\mapsto z^{|K|^s}$ at the required degrees $s=[F_I:K]\le a$.
Find a generator of $F_I/K$ by enumeration and a root of its
minimal polynomial in the corresponding fixed space.
These enumerations are in fields of relative degree at most $a$.
Computing powers, bases, products in $E$ and the relative
Frobenius adjustments uses polynomial work in the explicit
coordinate lengths per trial.

In particular, uniformly in $f=[K:k]$ and $a$, we have
\begin{equation}\label{eq:field-cost}
   |K|^{O(a)}=p^{O(fa)}\le p^{O(\NN)},\qquad
   h\le 2^{4a}\le p^{4\NN},\qquad
   \dim_k(E/K)=f(h-1).
\end{equation}
There are $p^{O_d(\NN)}\poly_d(\size_{\rm cur})$ local data and
even enumerating their triples leaves this form unchanged.
Arithmetic in $E$ costs a polynomial in $fh$ and $\log p$
with the indicated bases. The comparison below tries $h$ Frobenius
powers. When $h>a$ we never enumerate the $|K|^h$ elements of $E$.
\end{proof}

For $v=(\tau,\ldots)$ of the first kind put
\[
                       \lambda(v)=\phi_{\{v\}}(A_v)+K\in E/K
\]
using the additive quotient. This is independent of the chosen scalar defect since $P_v$ maps to one. Under $D$ the data are transported up to a single common $K$-Frobenius power. We next replace the function on indices by ordinary tensor coordinates.

\begin{lemma}[Linearity on the occupied positions]\label{lem:lambda-linear}
For a fixed scalar label and pair of free positions with an edge, these values define a $k$-linear function on the legal span of the $r$ occupied positions, with values in $E/K$.
\end{lemma}
\begin{proof}
Within one collection take a relation $\sum_j c_j\bigotimes_i\tau_{ji}=0$ among occupied pure tensors, including arbitrary choices of their supporting data inside the collection. Test the free pair in the complement of the collection at $X$. For every legal pair there the same relation holds among its evaluations, by linearity of $F$ on the full legal span. By Theorem~\ref{thm:kernel} the compression of $\sum_j c_j A_{v_j}$ to that complement is scalar. Subtract the scalar on all of $X$. The resulting element of the one tested algebra has rank at most $2lf<(1-\beta)\du_X$, since only the omitted rows and columns can contribute. Equation~\eqref{eq:fieldrank} sends it to zero. Thus the values satisfy the relation in $E/K$. In particular, a two-term relation between the same tuple with different supports gives equality.

For one variable with the other occupied directions fixed, the linear relations are generated by relations of length at most seven. Indeed every vector of the subspace satisfying the pairings with the other entries is a sum of at most three signed admissible directions. Use the split with a spare plane from Lemma~\ref{lem:no-edge}, choosing it perpendicular to the fixed entries as well, or a difference in linear type. Decompose successive partial sums and telescope as in that lemma. Any seven terms with their supports fit in one collection, by paired completion of the at most $7(2r+r)$ directions on either side. Therefore the values satisfy all one-variable relations. Theorem~\ref{thm:interpolate-all} yields the assertion.
\end{proof}

\begin{proposition}[A nonzero field comparison]\label{prop:fieldexit}
If these values are not all zero, their comparison up to common Frobenius gives a single proper subgroup for a continuing verification, or proves that no solution exists. The comparison uses only degree $d-2$.
\end{proposition}
\begin{proof}
Reject unequal field degrees, or different zero status. Use the same model for $E$ on both sides. For each scalar label and pair the function belongs to
\[
              \Hom_k((\mathcal T_{\rm occ})_0,E/K).
\]
Here $(\mathcal T_{\rm occ})_0$ is the invariant legal span of
Section~\ref{sec:pair-kernel}. Its dual is a quotient of the dual
word. Take a basis from the list of legal tuples and a $k$-basis
of the additive space $E/K$. The displayed module is a direct sum
of $f(h-1)$ copies of that dual quotient, where $h=[E:K]$.
Every copy uses the same $d-2$ moving positions. The multiplicity
labels are fixed by $D$.

Write $A,B$ for the complete arrays on both sides and $\sigma$ for
$|K|$-Frobenius. For each $0\le j<h$ compute by induction the
transporter for
\[
                         gA=\sigma^j B .
\]
This is one exponent for \emph{all} entries. Apply $\sigma^j$ to
the target before the call, so even the Frobenius action adds no
moving letter. By \eqref{eq:field-cost} both the number of trials
and the explicit length per trial are bounded by
$p^{O_d(\NN)}\poly_d(\size_{\rm cur})$.
Section~\ref{sec:data-cost} accounts for the exponent of this
input polynomial under induction.

As $\sigma$ commutes with $D$, their union is the transporter from the orbit $\langle\sigma\rangle A$ to $\langle\sigma\rangle B$. If nonempty, take one representative $g_0$. By Lemma~\ref{lem:fibre} the stabilizers returned and the differences $g_0^{-1}g_j$ generate the entire source orbit stabilizer $S$. Pull the original target back by a lift of $g_0$ and verify the original equation once under the preimage of $S$. In particular a generated difference need not fix $A$ itself.

If $S=D$, the rule $gA=\sigma^{j(g)}A$ gives a homomorphism $g\mapsto j(g)$ modulo the period of $A$, again by commutation. By perfection it is zero. For each label the value would then be constant on legal tuples by the transitivity argument of Proposition~\ref{prop:top-functional} applied to the occupied positions. Split any one direction $x$ as $(x+w)+(-w)$ with a fresh singular direction $w$ perpendicular to the tuple on the required sides. Both tuples are legal. Linearity makes the constant twice itself, giving zero. Thus a nonzero vector always yields a proper restriction.
\end{proof}

In the remaining case all values lie in the zero coset of $K$. Equivalently every chosen endomorphism has image in $K$ in every tested algebra containing it. We have made no auxiliary choice that must continue below a nonzero field comparison.

%% file: article/08-contraction.tex
\section{A single contraction and joint support}\label{sec:ordinary-node}

\begin{theorem}[A contraction or two constraints]\label{thm:ordinary-node}
After selection in Section~\ref{sec:values}, suppose we are in the distinct case or all field tests have passed with zero values. After an auxiliary enumeration of the indicated cost, either one contraction gives a necessary degree-$(d-1)$ comparison with the progress of Definition~\ref{def:progress}, or two axes give covariant constraints for Proposition~\ref{prop:low}. In the latter case every compatible full family of blocks avoiding these constraints in the moving complements has all readings zero.
\end{theorem}

\subsection{A lift and its pair contractions}

For each factor with a repeated occurrence reserve a paired support $A$ containing the auxiliary batches of Theorem~\ref{thm:kernel} simultaneously for all types, using the same coordinate pairs for corresponding potential edges. At most
\[
       2(d+1)\left(\binom d2+2d\right)
\]
dimensions per factor suffice. For other factors take $A=0$. Let $D^0$ be the product of the natural derived groups on the respective complements, fixing the auxiliary supports pointwise on both sides. Enumerate $D/D^0$ and pull back the target in each coset. The index of this single choice fits the preceding budget by the pointwise frame stabilizers of Section~\ref{sec:blocks}.

For each sign list and scalar multiplicity coordinate let $F$ be the function of Proposition~\ref{prop:top-functional} on $\mathcal T_0$ at the given affine point. Set
\begin{equation}\label{eq:ordinary-lift}
                        T=F\circ\mathcal P
\end{equation}
using these fixed auxiliaries. It is an ordinary multilinear function over $k$ in all positions. Every elementary insertion $U_e B_e$ defining $\mathcal P$ commutes with $D^0$, since the pairing is invariant and the inserted coordinates are fixed. Thus all the tensors in \eqref{eq:ordinary-lift} are covariant under $D^0$. The pointwise equality on legal tuples uses only that $\mathcal P$ fixes $\mathcal T_0$. For factors without incidence edges the retraction is just the identity. The small auxiliary supports are fixed as part of the subgroup used for comparison, so there is no assertion that this lift commutes with $D$ before the coset enumeration.

\begin{lemma}[Arbitrary frozen directions]\label{lem:all-pair-ranks}
In the repeated case take any two distinct positions at $X$. Fix arbitrary vectors at all other positions of $T$. The resulting $k$-bilinear form has rank at most
\[
       R=\beta\du_X+2lf,\qquad l=100(d+1)^3,\qquad f=[K:k],
\]
after subtracting a scalar pairing of the form $\Tr_{K/k}(\lambda b)$ if there is an edge, with no subtraction otherwise. The scalar is unique with this bound and is $k$-multilinear in the frozen directions.
\end{lemma}
\begin{proof}
Put all the frozen vectors and the auxiliary supports in a single tested collection $\mathcal C$, including both sides of the chosen supports and any needed completion for frozen directions. This fits the bound $l$ since the displayed auxiliary dimension plus $4d+16d+8$ is less than $l$. Work first on the complement of $\mathcal C$ at $X$. For two admissible free directions there, all steps of $\mathcal P$ involving either free position act as the identity. Indeed the free pair satisfies its own incidence, and all frozen inputs and all their replacements lie in the chosen collection. The remaining steps are the ordered sweeps on the frozen positions. They give a sum of legal frozen tensors inside $\mathcal C$ by the proof of Theorem~\ref{thm:kernel}. There are at least as many batches as required on those positions. In a factor without an edge the operator is the identity and only the splitting and independence part of that proof is needed. Include $8d+4$ spare split indices in each collection, even at a singleton factor with no auxiliary support. This is the $16d+8$ allowance above and permits the singular splittings there. Each resulting tuple at $X$ admits its own supporting summand of dimension at most $2r$ inside $\mathcal C$ by completion in that nondegenerate or paired space.

Consequently the evaluation at the free directions is a $k$-linear combination of the original pair readings with the occupied directions and supporting data in $\mathcal C$. In the endomorphism case all corresponding operators are in the same tested algebra and each has scalar image in its field quotient. Their combination minus a scalar identity has rank at most $\beta\du_X$ by \eqref{eq:fieldrank}. In the case without an edge use the joint image bound. Restricting to the complementary space and projecting the output does not increase these ranks. On that space the actual bilinear contraction and the indicated combination agree on admissible pairs. Theorem~\ref{thm:kernel} on two slots permits exactly a further scalar pairing in the edge case and none otherwise. The same statements hold for transposed data, by the trace identification. Removing that combined scalar on the whole space leaves at most $2lf$ additional rank from the omitted rows and columns.

Each nonzero scalar pairing has rank $\du_X$, and $3R<\du_X$ by the constants. Comparing two possible scalars gives uniqueness. Taking a sum in one frozen position and using the rank bound on the three errors shows additivity, hence $k$-multilinearity. This also gives a direct computation of the scalar tensors by testing all $\lambda\in K$ at the basis entries.
\end{proof}

\paragraph{Contractions and separate corrections at each output.}
For a given direction space at position 3, take every $v$ of that space, including zero. Use together all the sign lists with that direction space. In formed type identify the two directions with the same natural space by the earlier conventions. In linear type there are at most two separate lists of parameters, for columns and for rows. Let $T_v$ be the family of tensors $T$ contracted at position 3 with $v$. It is an ordinary degree-$(d-1)$ family. From here on all positions under discussion omit position 3.

In the repeated case, for each remaining position $i$ at $X$ define a corrected tensor for each member of the family by
\begin{equation}\label{eq:star-clean}
              T_v^{(i)}=T_v-
                \sum_{\substack{j:\ \{i,j\}\ \text{an edge}\\j\ne3}}
                       \Tr_{K/k}(\lambda_{ij}\, b_{ij}).
\end{equation}
Each pairing uses its two arguments, with the fixed ordering of the edge. Its coefficient from Lemma~\ref{lem:all-pair-ranks} uses all the others including $v$. The corrections in \eqref{eq:star-clean} involve only positions at $X$. In particular the value is unchanged on tuples legal just at those remaining $X$ positions, with the other factors arbitrary. In the distinct case use $T_v$ itself at the two outputs and make no correction.

For every other remaining $X$ position $j$, the contraction of $T_v^{(i)}$ leaving $i,j$ free now has rank at most
\begin{equation}\label{eq:star-bound}
                              R+df<\du_X/100 .
\end{equation}
The term on $\{i,j\}$ achieved the bound $R$, if needed. Every other term has rank at most $f$ there because at $i$ it factors through a single $K$-valued pairing with a frozen vector. This is why the corrections are made separately at each $i$. Subtracting unrestricted corrections for disjoint edges in the same tensor would invalidate this argument. For fixed $v$ the correction is uniquely determined by the \emph{uncorrected} $T_v$ by the low-rank test on each contraction. In particular an element of $D^0$ stabilizing that whole family stabilizes its corrections.

For each selected position and scalar tensor take its column space in $Y_i^*$ over $k$ after the indicated correction. This is the span of the functionals obtained by varying the other entries. Identify it with vectors in the appropriate natural or dual space via trace and, in formed type, the form. Enlarge to the $K$-span for that factor. For each parameter $v$ add all these spaces on the same side of each selected output factor, over all the sign lists and multiplicities using this parameter space. Call the resulting spaces $S_v^\eta$ with factor understood. For the repeated case include \emph{all} remaining positions at $X$ in this sum. For the distinct case only the two output positions are included. There is only one side for a formed factor. These spaces transform covariantly under $D^0$ with the corresponding action on the parameter. All the choices of multiplicity bases were fixed at the reference frames.

\subsection{Why a large column space pays}

If some $S_v^\eta$ has matrix-field dimension greater than $2\delta a$ in its factor of dimension $a$, use this one parameter on the source, interchanging points when necessary. Fix $v$ in $D^0$ by a further index at most the size of its direction space. In each coset compare the complete \emph{uncorrected} family $T_v$ with the corresponding contraction for the adjusted target. This is necessary by equivariance and uses one degree-$(d-1)$ comparison on the actual stabilizer of $v$. The dual direction spaces are underlying letters or their duals, so Section~\ref{sec:interfaces} applies. Continue with a verification of the full affine equation in each returned coset.

\begin{lemma}[Progress from a large column space]\label{lem:ordinary-charge}
Every resulting interval to a next natural node pays at the factor with the large column space.
\end{lemma}
\begin{proof}
Suppose it does not. At that factor use the perfect group of Lemma~\ref{lem:isolate} and the subgroup and splitting $Z\oplus C$ of Lemma~\ref{lem:pure}. Write $V=(K')^b$ for the new split-half letter, so that $\SL_b(K')$ acts on at most four copies of $V,V^*$ on each side and fixes $C$ or its dual part. These groups act trivially on all other old factors. They fix the family $T_v$ by the necessary comparison, hence all the corrections by their uniqueness. In the distinct case a single position of the paying factor remains, so every resulting column is fixed and belongs to the $C$ part on its side. Its dimension is at most $2\delta a$, including after taking spans over the matrix field.

In the repeated case fix the output $i$ and the directions at the other factors. For each remaining $X$ position $j\ne i$ project its test direction along the fixed part to the indicated copies on the relevant side. Denote by $A_j\le V$ and $B_j\le V^*$ the $K'$-spans of its components of the two kinds. For an output side let $Z_j$ denote the space obtained by putting $A_j$ in every copy of $V$ there and $B_j$ in every copy of $V^*$. Write $C_i$ for the fixed part on that output side.

Leave positions $i,j$ free, with the other directions fixed. Put $A_*=\sum_{h\ne i,j} A_h$ and $B_*=\sum_{h\ne i,j} B_h$ over the other remaining positions at $X$. Consider any splitting
\[
          V=V_0\oplus V_1,\qquad A_*\le V_0,\quad
          V_1\le\Ann B_*,\quad \dim_{K'} V_0\le8d .
\]
Then $\SL(V_1)$ fixes these frozen entries and the corrected tensor. The resulting map from position $j$ to the dual of position $i$ is an intertwiner. Its image is fixed pointwise, by \eqref{eq:star-bound}, since every nontrivial simple in the target has prime dimension at least $f'(b-8d)>\du_X/100$. The target here is a direct sum of trivial, natural and dual modules.

The common fixed space over these splits equals
$C_i+\sum_{h\ne i,j}Z_h$. Indeed take $V_1$ complementary to
$A_*\cap\Ann B_*$ in $\Ann B_*$ and complete it by a $V_0$
containing $A_*$. Then $\dim V_0\le\dim A_*+\dim B_*\le8d$.
For any $x\in V_0$ outside $A_*$ replace $V_0$ by the graph of a
map $V_0\to V_1$ vanishing on $A_*$ and nonzero at $x$. This is
an allowed split missing $x$, so $\bigcap V_0=A_*$. Dualizing
the splits by $(V_0,V_1)\mapsto(\Ann V_1,\Ann V_0)$ interchanges
$A_*,B_*$ and preserves the dimension bound. Hence
$\bigcap\Ann V_1=B_*$. Inserting the $j$th direction therefore
puts the column in $C_i+\sum_{h\ne i,j}Z_h$ for every $j$.

If the $A_h$ sum directly and the $B_h$ sum directly, intersecting these conclusions puts the column in $C_i$. This includes the case of just one other remaining $X$ position. For arbitrary directions $x_h$, let $A_{\rm old}=\sum_h A_h$ and
$B_{\rm old}=\sum_h B_h$. Choose $e_h$ so that all its $V$-components,
jointly over all copies and all $h$, are independent modulo
$A_{\rm old}$. Do the same for the $V^*$-components modulo
$B_{\rm old}$. There are at most $4d$ components of either kind to
add and $b>8d$. Expand multilinearly using
\[
                       x_h=(x_h+e_h)-e_h .
\]
In each term the argument at $h$ is either $x_h+e_h$ or $e_h$,
with the sign outside the tensor. No term uses $x_h$ alone.
Modulo the old spans both choices have exactly the components of
$e_h$. Thus a relation on either side projects to a relation among
the chosen independent components, forcing every coefficient to
vanish. Both required sums are direct in every term, even if the
original directions coincide. All resulting columns lie in $C_i$,
so the original column does too. This use of multilinearity is
valid on all inputs of the corrected tensor.

The same $K$-space $C_i$ on each fixed side contains the columns for all labels and positions on that side, so $\dim_K S_v^\eta\le2\delta a$. This contradicts the test.
\end{proof}

\subsection{Recovering one ordinary tensor on the small supports}

Suppose that every $S_v^\eta$ passes the small test. The following elementary fact allows the corrected tensors for different $i$ to be used together. For subspaces $S_i\le Y_i^*$ over $K$ use the prime-field dual through trace. A tensor is supported at $i$ in $S_i$ when it vanishes for the $i$th input in the annihilator $S_i^\circ$. This annihilator is a $K$-subspace because $S_i$ is closed under scalars.

\begin{lemma}[Simultaneous support]\label{lem:simultaneous-lift}
Use $r\ge2$ directions at a single factor $X$, $r\le d$, with an arbitrary coefficient space. Suppose a linear function on the legal span has, for every position $i$, a multilinear extension supported at that one position in $S_i$, with $\dim_K S_i\le 2\delta a$. There is a unique multilinear extension supported in all these spaces simultaneously. With supports of this size, addition of legal functions respects their extensions whenever all three have such extensions. This holds even if their individual supports differ.
\end{lemma}
\begin{proof}
Use the retraction of Theorem~\ref{thm:kernel} with all its auxiliary spaces in the appropriate annihilators. In linear type take the whole auxiliary paired space with its columns annihilating all specified row constraints and its rows annihilating all column constraints. In formed type take split planes perpendicular to all the constraints. The completion argument of Section~\ref{sec:blocks} permits these choices even for the sums of the supports from three functions, since at most $6d\delta a$ constraints occur on either side and only $O(d^3)$ auxiliary indices are needed.

Every elementary correction preserves the subspace of tensors with input in $S_i^\circ$ at position $i$. Indeed it either leaves that position unchanged or uses an auxiliary direction there. Apply the given function after this retraction. For an input in that subspace we can evaluate the result of the retraction by the extension supported at $i$, since its image is in the legal span. The value is zero. Thus this construction works for all $i$ simultaneously.

Any extension with all the stated supports is fixed by precomposition with the retraction. Each insertion term has an auxiliary entry in a constrained position, so its evaluation is zero. This proves uniqueness. For three functions use one retraction avoiding all three systems. The same argument proves exact addition of their extensions. The choice of this retraction has no effect on the resulting tensor.
\end{proof}

In the repeated case apply Lemma~\ref{lem:simultaneous-lift} to the restrictions of the individual $T_v$ to the legal span at the remaining $X$ positions only, taking the other directions as coefficient axes. The extensions required in its hypothesis are precisely \eqref{eq:star-clean}. Use the spaces $S_v^\eta$ at their respective positions. This gives ordinary tensors $B_v$. They agree with $T_v$ on every tuple legal at these positions and satisfy
\begin{equation}\label{eq:exact-slice-sum}
                 B_{v+w}=B_v+B_w\qquad\text{on all inputs}.
\end{equation}
Here $T_v$ itself varies linearly in $v$, and the same retraction can be used for the three support systems in the proof. In the distinct case simply take $B_v=T_v$. Both cases now have \eqref{eq:exact-slice-sum}, with the first and second column spaces contained in the corresponding $S_v^\eta$.

\subsection{Finishing by the ordinary two-axis inequality}

For each parameter space separately, take on each output side the largest $k$-subspace maximizing
\begin{equation}\label{eq:two-slope}
                         2\mathbb E_v\dim_k(W\cap S_v^\eta)-\dim_k W
\end{equation}
for uniform $v$ including zero. It is $K$-linear since multiplication by any nonzero scalar fixes the family and therefore the largest maximizer. Its matrix-field dimension is at most $4\delta a$. Use the largest-maximizer algorithm of Appendix~\ref{app:list}
on these upper spaces. Its polynomial dependence on the list length
$p^{\dim_k Y_3}\le p^{\NN}$ is part of the local cost. For one scalar tensor at a time apply the proof of Proposition~\ref{prop:ordinary} over $k$ to $B_v$, using these upper spaces on axes 1 and 2. All other positions form the coefficient space. The strict half-dimension intersection bound holds after either quotient for every nonzero subspace, so both rank losses together have conditional mean strictly less than the first flattening rank when that rank is positive. Identity~\eqref{eq:exact-slice-sum} and uniformity of $v+w$ force every projected $B_v$ to be zero.

Sum the resulting constraints on each side over the at most two parameter spaces. Project to the moving complement of its auxiliary support, on the correct side. The dimensions are at most $8\delta a$ on each side, hence at most one hundredth of the corresponding moving dimension. These spaces are covariant under $D^0$. A full system of small blocks in the moving complements avoiding the constraints has all readings zero. Indeed its directions are legal, the two output directions annihilate the corresponding constraints, and its third direction is among our parameters. On this input $B_v$ agrees with $T_v$ and the latter gives the original reading by \eqref{eq:ordinary-lift}. This applies to all axis coordinates by changing the bases in the blocks. Proposition~\ref{prop:top-functional} thus gives the asserted full mark vanishing.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:ordinary-node}]
Use the computed small constraints to match the subspaces and solve as in Section~\ref{sec:stabilizer}. The fixed auxiliary supports now occur at possibly several factors, each of dimension bounded in terms of $d$. Split off all of them, so a layer using one of them drops degree. The moving dimensions are $a-O_d(1)$ at each affected factor, with the explicit loss bounded by the displayed auxiliary size, so the middle-group and dimension estimates still hold. The remaining all-middle comparison is completed and merged before any further fibre. Every continuing single comparison shrinks an output position by a constant fraction. In the distinct case either output has prime dimension at least $\du_{X_2}$. In the repeated case the common output factor is $X$. This pays for the auxiliary choices. In a high case the same budgets, now including the single parameter, are paid by Lemma~\ref{lem:ordinary-charge}.

Each individual contraction has polynomial dimension per single
product at fixed $d$. Listing the parameters and computing the optimizers fits in $p^{O_d(\NN)}\poly_d(\size_{\rm cur})$ time. Use one high parameter on either side if present, reversing the problem when necessary, and the canonical constraints if both points pass the small tests.
\end{proof}

%% file: article/09-degree.tex
\section{Detecting lower degree in an arbitrary module}\label{sec:detect}

We need to recognize the degree of the remaining module when all its full marks vanish. The following criterion uses the group action, including on nonsplit extensions. Let $B$ be a product of at most $d$ classical groups as before with each natural dimension greater than $64(d+1)$. Let $Y_\nu$ denote their natural modules over $\kk$. Put $\Wcal_t$ equal to the direct sum of every word of length from zero to $t$ in the letters $Y_\nu,Y_\nu^*$, tensoring over $\kk$. All small blocks below have width four.

\begin{theorem}[Difference criterion]\label{lem:detect}
Let $0\le t<d$ and let $U$ be a finite-dimensional $\kk B$-module. Suppose that for every list of $t+1$ compatible small blocks and every choice of elements in their block groups,
\begin{equation}\label{eq:difference}
               (h_1-1)\cdots(h_{t+1}-1)U=0 .
\end{equation}
Then every simple section of $U$ is a composition factor of $\Wcal_t$. Conversely \eqref{eq:difference} holds on $\Wcal_t$ and every section of it.
\end{theorem}
\begin{proof}
The converse follows by assigning a separate letter to each block. For the forward assertion extend scalars to $\cl$ and consider an absolute simple section. The identity passes to every such section. We detail how it bounds the length of representing words.

\paragraph{From the finite group to weights.}
Pull back along the finite simply connected covers, using spin for the orthogonal groups. The pullbacks are simple by surjectivity. Theorem~43 of \cite{St} realizes each factor as the restriction of a simple rational module of the simply connected algebraic group. Its highest weight is $p^h$-restricted for group parameter $p^h$. The matrix field has degree $h$ over $\kk$ except for the unitary group, where it has degree $2h$. The twisted groups in use are \({}^2A\) and \({}^2D\). By Theorem~41 there the rational module has the form
\[
            L(\theta)=\bigotimes_{i=0}^{h-1} L(\theta_i)^{[i]},
           \qquad \theta=\sum_{i=0}^{h-1}p^i\theta_i ,
\]
where fundamental coefficients of each $\theta_i$ lie in $[0,p-1]$. Absolute simples for the product are external tensor products. We use the algebraic group on the same vector space to deduce consequences of the finite identity.

A tuple of torus weights occurring in this product cannot have $t+1$ disjoint pairs of indices with nonzero pairings against their difference coroots, counting across the factors. In types $B,C,D$ we may use sum coroots as well. To verify this, take one elementary transvection of parameter one in each of $t+1$ disjoint blocks. Either orientation is allowed. In linear type these are root elements for differences of coordinates. In a formed group of type $B,C,D$ the paired elementary matrix is a root element for $\epsilon_i-\epsilon_j$, with the same root subgroup in the simply connected cover. The two chosen hyperbolic indices can be taken in the split part, also in minus type. In unitary type, over the algebraic closure the matrix is a product of two root elements on disjoint coordinate pairs, the second from the conjugate inverse transpose.

Conjugate the entire zero identity by the algebraic torus in the rational representation. The root parameters can be varied independently through all nonzero elements of $\cl$. The corresponding roots are linearly independent characters on disjoint pairs, and the map of tori to those parameters is surjective over the algebraic closure. In type $A$ use unused coordinates for determinant adjustment. The isogeny in spin type is surjective on algebraically closed points. The matrix identities are polynomial in the parameters, so zero parameters are allowed by specialization. In particular in unitary type we may remove the second root element. This step does not interpolate from the small finite field.

For the resulting disjoint root pairs use the generators in both orientations. The identity $(uv-1)=(u-1)+u(v-1)$ and commutation between different pairs give the same zero product for differences of arbitrary elements of the respective algebraic root $\SL_2$ groups. Conjugate by Weyl representatives to move the pairs and change signs. In type $D$ an unused index permits an even number of sign changes. In each of these $\SL_2$ groups choose a diagonal element. If the stated coroot pairings are nonzero integers, choose its parameter to have that power different from one. This is possible even for a multiple of $p$ over $\cl$. The product now acts by a nonzero scalar on the specified weight, a contradiction.

\paragraph{Highest weights and their digits.}
In type $A$ write weights as coordinate tuples modulo a common additive constant. Absence of $t+1$ disjoint unequal pairs implies that all but at most $t$ entries are equal. In fact after a maximal selection of such pairs the remaining at least $a-2t$ entries are equal, and any $t+1$ exceptions could be paired with them. Normalize the common value to zero. In types $B,C,D$ there are at most $t$ nonzero entries. Any pair containing a nonzero coordinate has at least one of its sum and difference nonzero, so more than $t$ such entries would supply the forbidden pairs with spare indices. This excludes half-integral spin tuples.

Apply this to the dominant highest weight of each factor. In type $A$ its positive part is a partition and its reversed negative part, with signs changed, is a partition. In the formed root types there is one nonnegative partition since the final coordinates vanish. Fundamental coefficients are the consecutive jumps including the final jump to zero at each occupied end. All middle coefficients and, in the orthogonal types, the spin-node coefficients are zero. The digit partitions of every $\theta_i$ are supported on the same ends, since the fundamental coefficients are nonnegative and the digits are taken coordinatewise in this basis. Let $w_i$ denote the sum of the sizes of the partitions of a digit in one factor.

\paragraph{Partial polarization with no degree bound.}
We give a direct argument for the weights we need. For a partition $\lambda$ on one end of one digit, let $b$ be its number of nonzero rows, let $l=|\lambda|$ and put $m_j=\lambda_j-\lambda_{j+1}$ for $1\le j\le b$, where $\lambda_{b+1}=0$. Thus $0\le m_j<p$. For any $0\le r\le l$ with $s=b+r$ coordinates available on this end, we can obtain a weight with $r$ specified entries equal to one and all its other entries on this end supported on at most $b$ further coordinates. Use minus ones on the negative end. The choices on different ends can be made simultaneously. In the case $r=l$ this recovers the nonvanishing direction of the Schur functor criterion \cite[Lem.~5.8(iii)]{BK}, for which $s=l$ already suffices. The partial assertion will let us work even with $l$ much larger than the rank.

For each column of height $j$ take the wedge of the first $j$ natural basis vectors of the highest flag. Use a totally singular flag in formed types, and the reversed dual flag at a negative end in type $A$. Their tensor $v$ over both ends of the digit is highest. Its cyclic module has the digit simple as a quotient. The coefficient of $v$ along its highest weight is well defined on this quotient. Indeed that weight space in the cyclic module is one-dimensional, and the kernel, being torus invariant and missing $v$, has zero projection there.

On an end use an $s\times s$ matrix $G$ acting on the selected coordinates, using the action on the reversed dual at a negative end. Pair it with the inverse transpose on the opposite half in formed types. In type $A$ balance determinants on a spare unused coordinate. These are algebraic group actions over $\cl$, with lifts to the spin group where needed. In the coefficient of $v$ in $Gv$, this end contributes
\[
          P(X)=\prod_{j=1}^b \det(X_{[j],[j]})^{m_j},
                 \qquad X=G_{[b],[b]},\quad [j]=\{1,\ldots,j\}.
\]
Disjoint ends contribute multiplicatively. This same coefficient therefore occurs on the simple quotient.

Give each entry $X_{uv}$ cost $uv$, adding costs on monomials. The unique least-cost term of each principal determinant is its antidiagonal, by strict rearrangement. The antidiagonals for different $j$ have disjoint cells since $u+v=j+1$. Thus the unique least-cost monomial $X^a$ of $P$ has coefficient $\pm1$ and \emph{each} exponent is less than $p$. Choose any $r$ occurrences from it and write their cells $c_1,\ldots,c_r$ with multiplicities $a'_c\le a_c$. For independent variables $z_i$ and a variable $b\times b$ matrix $Y$,
\[
  [z_1\cdots z_r]\ P\Big(Y+\sum_{\nu=1}^r z_\nu E_{c_\nu}\Big)\ne0 .
\]
Indeed its coefficient of $Y^{a-a'}$ is
$\pm\prod_c a_c!/(a_c-a'_c)!$, nonzero in the field, with no contribution from another monomial. Here $E_c$ is a matrix unit. We never divide by $l!$ or $r!$.

One can even choose $Y$ over $\kk$ to keep this coefficient nonzero. It is homogeneous of degree $l-r$ in $Y$, and the monomial just found has all exponents below $p$. Reducing entrywise by $y^p-y$ preserves that monomial, since every change strictly lowers total degree. The nonzero reduced polynomial cannot vanish on the whole prime-field grid, by univariate interpolation in each variable. This argument treats the $z_\nu$ as formal variables throughout.

The argument of $P$ is the top $b$-square in
\[
               L\operatorname{diag}(z_1,\ldots,z_r,1,\ldots,1)R .
\]
For the first $r$ columns of $L$ and rows of $R$ use rank-one factorizations of the units, and for the remaining $b$ use $Y I_b$. We only prescribe the top $b$ entries of the columns and the first $b$ entries of the rows. These prescribed rows of $L$ and columns of $R$ both have rank $b$. Indeed $m_b>0$, so the determinant of this top square is nonzero as a polynomial in the $z_\nu$. Thus both partial bases complete to invertible matrices even over $\kk$. If $r=l$ omit $Y$ and its $b$ additional positions by homogeneity, using the same rank argument. For $r=0$ one can simply use the original highest weight.

In the simple quotient this coefficient compares the vector after $R$ with the highest coordinate after $L$, through the displayed diagonal. All the intervening vectors can be lifted to tensors using only the indicated end spaces, since the block changes preserve them. Expanding by torus weights therefore gives a weight with the $r$ indicated exponents one, all remaining contributions on that end confined to the other $b$ positions. At the dual end the signs reverse. The unused determinant correction contributes nothing. This proves the assertion.

If the total of the $w_i$ across all factors and digits exceeds $t$, allocate exactly $t+1$ selections among their ends, with $r$ at most the size of each corresponding partition. In each digit the sum of the row counts is at most $t$ by the highest weight test, so the required blocks fit. Using independent Weyl permutations in the tensor factors, place the selected entries in disjoint positions within each group. Put all the remaining entries in one common reserve of $t$ other positions per group, reusing those positions between digits. Each selected coordinate of the combined weight is then $\pm p^i$ and has a fresh zero partner. Even a split half has ample positions under the rank hypothesis. This contradicts the disjoint pair test and proves $\sum w_i\le t$, including when $t=0$.

\paragraph{Returning to finite words.}
The same wedge construction realizes each digit simple in a word of length $w_i$, since wedges are quotients of tensor powers in all characteristics. Twist back and tensor these sections, which is exact over a field, and restrict to the finite groups. Every required finite twist is present in the scalar extension of a prime-field natural letter or its dual, since the matrix-field embeddings include all exponents $0,\ldots,h-1$. All these letters factor through the natural groups. The identified finite simple therefore occurs in $\Wcal_t\otimes\cl$.

Finally the semisimple quotient of a finite group algebra over a finite field is a product of matrix algebras over finite fields. On extending scalars its radical extends to a nilpotent ideal and its quotient stays semisimple by separability. Distinct prime-field simple types have disjoint sets of absolute constituents. This proves the required descent.
\end{proof}

\begin{corollary}[Use with full marks]\label{cor:marks}
If $U$ is a section of a sum of words of length at most $d$ and every full product $E$ of $d$ compatible small projections annihilates $U$, its simple sections occur in $\Wcal_{d-1}$.
\end{corollary}
\begin{proof}
On each ambient word the product of $d$ corresponding group differences equals that product times $E$. Indeed the product can survive only if each block is used, and then the projection is the identity. This equality passes to every section. Apply Theorem~\ref{lem:detect}.
\end{proof}

\subsection{Producing lower-degree presentations}

Write $\Wcal=\Wcal_{d-1}$. Suppose all simple sections of $U$ occur in $\Wcal$, as above. 
\begin{lemma}[Annihilator powers]\label{lem:ideal}
One can construct a filtration of $U$ of length at most $\dim_{\kk} U$ whose every layer has an explicit subquotient presentation of degree at most $d-1$. The total size of these presentations is polynomial for fixed $d$.
\end{lemma}
\begin{proof}
Compute the unital algebra and its two-sided ideal
\[
 A=\Span_{\kk}\{\rho_{U\oplus\Wcal}(b): b\in B\},
 \qquad I=\ker(A\longrightarrow\End_{\kk}\Wcal).
\]
Close the identity under multiplication by generators and take a kernel of a linear map. Every simple section of $U$ is annihilated by $I$, because it occurs in $\Wcal$. A composition series therefore shows $I^{\dim U}U=0$. The spaces $U_j=I^jU$ can be computed directly without computing that series. For $M_j=U_j/U_{j+1}$ the action factors through $A/I$.

Set $w_0=\dim\Wcal$, $m_j=\dim M_j$, and choose bases $(w_a)$ of $\Wcal$ and $(v_l)$ of $M_j$. The maps of left modules
\begin{equation}\label{eq:regular}
 A/I\hookrightarrow\Wcal^{\oplus w_0},\quad t\mapsto(tw_a)_a,
 \qquad
 (A/I)^{\oplus m_j}\twoheadrightarrow M_j,\quad (t_l)\mapsto\sum_l t_l v_l
\end{equation}
are injective and surjective respectively by faithfulness and the identity element. The image of $m_j$ copies of the first map, modulo the transported kernel of the second, presents $M_j$ in $\Wcal^{\oplus w_0m_j}$. All maps are computed by linear algebra. In particular we have not assumed that $U$, its layers, or $\Wcal$ are semisimple.
\end{proof}

\paragraph{Interface and multiplicities.}
We will have $\dim U=u_0$ and $\dim_{\kk} Y_\nu\le\NN$. Therefore
\begin{equation}\label{eq:multiplicity}
 w_0\le\sum_{\ell=0}^{d-1}(2d\,\NN)^\ell,\qquad
 \sum_j w_0m_j=w_0u_0,\qquad
 \sum_j\dim(\Wcal^{\oplus w_0m_j})=w_0^2u_0 .
\end{equation}
When the action on $U$ factors through a map to $B$, pull these presentations back by that map. Each $Y_\nu$ and its dual used below is a section of a current slot or its dual over $\kk$. Thus the presentation rule of Section~\ref{sec:interfaces} expresses the layers on the original list, of total prime dimension at most $\NN$. This expansion has total ambient dimension at most $w_0u_0\sum_{\ell<d}(2d\,\NN)^\ell$. The copies are fixed labels.

Process the layers successively using Lemma~\ref{lem:fibre}. At any step the presentation can be restricted to the subgroup returned by the preceding comparison, with translations in the new quotient coordinates. At $d=4$ the cost is
\[
        \sum_{j:m_j>0}p^{O(\NN)}\poly(\size_j,\log p)
                  \le p^{O(\NN)}\poly_4(\size_{\rm cur},u_0,\NN,\log p)
\]
by Interface~\ref{int:cubic}. For larger $d$ substitute the induction hypothesis. These are sums, also for nonsplit extensions with a new translation on every fibre.

%% file: article/10-flags.tex
\section{Solving inside the subspace stabilizer}\label{sec:stabilizer}

Theorem~\ref{thm:ordinary-node} gives constraints on one or two factors, for the full product $D^0$ acting on the moving complements of the auxiliary spaces. The constraints are covariant under $D^0$. We must match them, retain the entire source stabilizer and handle its action between the layers of a flag.

Describe the construction at one constrained factor $\nu$, writing $X$ for its moving space of dimension $a$ over $K$ in this section. Write $U^+,U^-$ in linear type and $U$ in formed type for the given constraints there. Each has dimension at most $a/100$, since at most $2(d+1)(\binom d2+2d)$ dimensions were removed in the auxiliary choice and each bound before projection was $8\delta$ times the original dimension.

\begin{lemma}[Subspace matching]\label{lem:match}
The transporter of the indicated constraints under $D^0$ can be computed, including the source stabilizer, in time $p^{O_d(\NN)}\poly_d(\size_{\rm cur})$.
\end{lemma}
\begin{proof}
Match each constrained factor independently and leave all others unrestricted. In linear type match $U^+$ and $Z=\operatorname{Ann}U^-$ in $X$. In bases adapted to the intersection, the two residual parts and a complement to the sum, the dimensions determine equivalence under $\GL$. The stabilizer consists of invertible block matrices in which a column block may map to a row block only if the latter belongs to every specified subspace containing the former. It is generated by the diagonal general linear groups and the allowed elementary off-diagonal matrices, by block elimination. Intersect the coset with $\SL$ using the determinant, of index at most $|K|$.

In formed type first use the full isometry group. Match the restrictions of the given form on the two subspaces, after an arbitrary linear identification of their coordinate spaces. This is a complete degree-at-most-two comparison for $\GL_{\dim U}(K)$ on the underlying prime-field space. A $K$-valued bilinear or Hermitian form is a list of $\kk$-bilinear forms. For a quadratic form take the prime-field coordinate quadratics, presented as symmetric quotients. Equality as forms follows from their values on basis vectors and pairwise sums also over $\mathbb F_2$. The action is by linear change of variables, with inverses chosen in accordance with the direction of the isometry. Thus \eqref{eq:base} applies in dimension $O(f_\nu\dim U)\le O(\NN)$ even when the restrictions are degenerate.

By Witt extension in the ambient space of nondegenerate polar or sesquilinear form \cite{Taylor}, every resulting subspace isometry extends. For each required basis image, find one extension by successively transporting vectors with the remaining pointwise stabilizer on the natural vector domain of size $p^{f_\nu a}\le p^{\NN}$. The same computation gives the pointwise kernel. One extension of a matching isometry, lifts of the source isometry generators and this kernel give the full answer. Obtain generators of the full isometry group by
Appendix~\ref{app:operations}. Intersect with the natural derived group, of index one in symplectic type, at most $|K|+1$ for the unitary group and at most four in orthogonal type. All coset intersections here are point transporters on the appropriate coset action. In particular they retain every lift in the required group.
\end{proof}

After the match pull the target back. Let $L\le D^0$ be the full stabilizer of the source constraints. At each constrained factor $\nu$ we construct a large space $C$ and an invariant flag with just one large section.
\begin{itemize}
\item In linear type take $0\le U^+\cap Z\le Z\le X$, with $Z=\operatorname{Ann} U^-$. Choose $C$ complementary to $U^+\cap Z$ in $Z$, and choose its complement in $X$ to contain $U^+$. Its dual complement contains $U^-$. The middle section is represented by $C$, with every other section of dimension at most $a/100$.
\item In formed type let $R=U\cap U^\perp$ for the polar or sesquilinear form. Use $0\le R\le U^\perp\le X$ and take $C$ complementary to $R$ in $U^\perp$. It is nondegenerate for the pairing and $C^\perp$ contains $U$. Again the outer dimensions are at most $a/100$. In orthogonal type retain the quadratic form restricted to $C$.
\end{itemize}
Use the dual flags as required and omit vacuous sections. In both cases $\dim C\ge 0.98a$. Write $B$ for the product obtained from $D^0$ by replacing each constrained factor $\nu$ with the natural derived group $D_C$ acting on its own $C$ and trivially on its chosen complement. Then $B\le L$.

\begin{lemma}[Control of the middle section]\label{lem:middle}
In $p^{O_d(\NN)}\poly_d(\size_{\rm cur})$ time one can restrict $L$ to $L_0$ of index at most $p^{O(\sum_{\nu}\du_{X_\nu})}$ containing $B$, with the sum over constrained factors. There is a homomorphism $L_0\to B$ identical on $B$ and inducing the action on the middle sections and all other moving slots.
\end{lemma}
\begin{proof}
Use the action on each $C$ via its middle section and the identity map on the unconstrained group factors. Require this action on $C$ to belong to $D_C$. The image before this requirement lies in $\GL(C)$ in linear type and preserves the induced pairing in formed type. The indices are as in Lemma~\ref{lem:match}, except possibly in characteristic-two orthogonal type. In that case the quadratic form need not vanish on $R$, so it need not descend. The induced action still preserves the nondegenerate alternating polar form. Quadratic forms on $C$ of that polar form differ by sums of scalar multiples of squares of coordinates. Thus the orbit of the chosen refinement has size at most $|K|^{\dim C}\le p^{\du_X}$. Its isometry group has index at most four over $D_C$. This proves the claimed index in all cases. Traverse the coset action of each middle image on cosets of its $D_C$ by membership and take the joint preimage. Block-diagonal elements of $B$ show surjectivity and the identity restriction.
\end{proof}

\begin{proposition}[The low branch]\label{prop:low}
After the match the entire comparison is a sequence of lower-degree calls and at most $3^d$ same-degree single comparisons. In every same-degree child at least one constrained natural slot has dimension at most $a/100$ in place of its moving dimension $a$, with its field unchanged. No coset choice from Lemma~\ref{lem:middle} continues to a same-degree child.
\end{proposition}
\begin{proof}
Compute the cyclic submodule
\[
                     V=\Span_{\kk}\{l\wh x:l\in L\}
\]
under the full constraint stabilizer by closing a span under generators. Reject a pulled-back target outside $V$. Every compatible family of $d$ small marks in $B$ satisfies
\begin{equation}\label{eq:ann-cyclic}
                             E_{\Bcal}V=0 .
\end{equation}
Indeed a full family in $B$ avoids all the constraints and all fixed auxiliary spaces. For every $l\in L$, the family transported by $l^{-1}$ still avoids them, so the assumed vanishing at $\wh x$ gives $E_{\Bcal}l\wh x=0$. This argument works even though $L$ need not normalize the displayed copy of $B$.

Filter $V$ first by $V\cap Q$ and its trivial affine quotient. Intersect $V\cap Q$ with the flag induced on $Q$ by the slot flags. Split off the fixed auxiliary spaces, and then refine one slot at a time by the indicated flags. Every linear layer is a subquotient of a product of the indicated sections with the original $L$-action. Process the layers by Lemma~\ref{lem:fibre}, carrying the full subgroup remaining at each step.
\begin{enumerate}
\item If any fixed auxiliary space occurs, expand it in a basis and drop degree.
\item If an outer section at a constrained factor occurs and no fixed block occurs, use a same-degree single comparison. This gives at most $3^d$ same-degree children.
\item Otherwise consider the layer on all middle sections and unconstrained moving slots. The linear action of $L_0$ factors through $B$ by Lemma~\ref{lem:middle}, and the actual subgroup $B$ acts by this same representation. Equation~\eqref{eq:ann-cyclic} descends to the layer. Section~\ref{sec:detect} gives explicit lower-degree presentations of a filtration, equivariantly for $L_0$ by pullback.

If $S\le L$ is the current subgroup, traverse $S/(S\cap L_0)$ on this layer only, with at most $[L:L_0]$ cosets. In each coset solve the lower-degree layers under $S\cap L_0$ and subsequent subgroups. Merge all the resulting answers in $S$ \emph{before} moving to the next layer of the original flag. This is a complete transporter for the present equation, so the union is a single coset or empty. There is no continuing choice of a middle coset.
\end{enumerate}
Only a stable flag of the linear action is needed. The affine translation in a later fibre can be nonzero even if the linear action factors through $B$. Keep it on the generators of the actual current subgroup. Nothing requires the translation to descend through that homomorphism. Every slot layer and every presentation can be evaluated in the original faithful group. This proves the assertion, including the unipotent part of $L$.
\end{proof}

%% file: article/11-recursion.tex
\section{Algorithm, complete output and running time}\label{sec:algorithm}

\subsection{The procedure}

We prove Theorem~\ref{thm:main} by induction on the degree, using \eqref{eq:base}. At the beginning of each degree problem process the chain of fixed summand labels by Lemma~\ref{lem:fibre}. A lower-degree subquotient uses the induction hypothesis. A \emph{single comparison} of degree $d$ has one product of $d$ slots and a subquotient of it. All later fibre translations are given on the actual current group. For a coset $vS$, pull back the target by $v^{-1}$ under the full affine action, solve under $S$ and left multiply the output by $v$. All unions of complete answers to the original equation are merged by Lemma~\ref{lem:fibre}. If a test is used on the target instead of the source, reverse the comparison and invert the complete final answer, using $(vS)^{-1}=v^{-1}(vSv^{-1})$.

A zero quotient accepts the whole current group. With trivial
linear action we solve the additive translation equation directly. In general a zero source need not be fixed. Apply
Algorithm~\ref{alg:article} to each remaining single comparison.

\begin{algorithmoutline}{One product of degree $d$ on the current fibre}\label{alg:article}
\begin{enumerate}
\item \textbf{Refine the group and slots.} Apply Section~\ref{sec:structure} until a strict degree drop, a slot refinement with new single comparisons, or a natural node. In the last case enumerate $J/D$ and use the full preimage of $D$ in each coset. Apply Lemma~\ref{lem:trans} to this preimage. The reduced problem on $Q$ has an affine action of $D$. Retain also the original problem before dividing by the invisible translations.
\item \textbf{Choose two outputs and a contraction position.} Use the three cases of Section~\ref{sec:values}. In the distinct case proceed to step 4.
\item \textbf{Test the pairs.} Use Section~\ref{sec:values} without fixing any auxiliary coordinates. Use a single failed collection if available and the comparison of Proposition~\ref{prop:fail}. Otherwise reject unequal field degrees or a zero status mismatch. For nonzero field values use Proposition~\ref{prop:fieldexit}, merging the target orientations before continuing. For zero values proceed to step 4.
\item \textbf{Use ordinary contractions.} Enumerate the auxiliary choices of Section~\ref{sec:ordinary-node}. Under $D^0$ test all parameters on both points. If some column space is large use one such parameter, its stabilizer and the uncorrected tensor comparison. Otherwise match the constraints and use Proposition~\ref{prop:low} with all fixed auxiliary spaces, merging all middle choices locally.
\end{enumerate}
\end{algorithmoutline}
\paragraph{Full verification and lifting.}
A necessary comparison means a complete comparison of the indicated measurements in the group fixing the chosen frames. For each nonempty answer to it, take the \emph{full preimage} of its coset, and make one single comparison of the entire equation before the invisible translation reduction, using the same natural slots. This step verifies every discarded condition. The subgroup of this coset stabilizes the source measurements used for a failed test, a nonzero field orbit or a high contraction. This is the subgroup fact needed in Lemmas~\ref{lem:isolate}--\ref{lem:pure} and their applications. Comparisons on genuine low-degree layers or smaller fibres solve the reduced equation completely and lift by Lemma~\ref{lem:trans}. The latter correction can be applied separately in any full preimage of a coset, since its subgroup contains the invisible kernel. This also permits different fixed-block cosets to finish by different procedures.

All these operations are exact. In particular every solution of the original equation survives the necessary comparisons in its coset. The subspaces used in a small-cover case are intrinsic and the remaining problem there is solved on the full stabilizer, including its action between layers. Passing to a subgroup during a fibre comparison preserves the remaining invariant flags. The output is therefore the complete transporter by induction, subject to termination, which we show next.

\subsection{One linear potential for the structural indices and the frames}

Consider a path at the same degree through natural nodes. At each position $i$ write $u_i,f_i,S_i$ for the data of one node and use primes for the next. For fixed $p,u_i,f_i$ the possible orders of the natural groups belong to a list of size at most six, using the linear, symplectic, unitary and three orthogonal alternatives. Let $r_i$ count the distinct orders in that list strictly smaller than $|S_i|$. Thus $0\le r_i\le5$. Write $i\sim j$ for linkage and $\sigma_i=1$ for a non-self-dual letter, $0$ otherwise. Define the nonnegative integer
\begin{equation}\label{eq:potential}
 \mathcal P(D)=
 \sum_i\big((64+4d)u_i-(16-r_i)f_i+\sigma_i u_i\big)
       +\sum_{i<j,\ i\not\sim j}\min(u_i,u_j) .
\end{equation}
It is $O_d(\NN)$ even when field degrees are unbounded. It is used only for the proof.

Write $\Delta_i=u_i-u_i'\ge0$ and $\Delta=\sum_i\Delta_i$. Let $\mathcal F$ be the set of positions where at least one of $(u_i,f_i,|S_i|)$ changes. For an interval define
\begin{align*}
      F_*&=\sum_{i\in\mathcal F} f_i',&
      H_*&=\sum_{\sigma_i=1,\ \sigma_i'=0} u_i',&
      L_*&=\sum_{\substack{i<j,\ i\not\sim j\\ i\sim' j}} u_i'.
\end{align*}
Newly linked slots have equal new dimension. We claim that
\begin{equation}\label{eq:potential-drop}
       \mathcal P(D)-\mathcal P(D')
                     \ \ge\ \Delta+F_*+H_*+L_* .
\end{equation}
Indeed at a single position the loss in the field term satisfies
\[
         (16-r_i')f_i'-(16-r_i)f_i
                 \ge \chi_{\mathcal F}(i) f_i'-33\Delta_i .
\]
Here $\chi_{\mathcal F}$ denotes the indicator function. If $2u_i'\le u_i$, use $f_i\le2\Delta_i$ and $f_i'\le\Delta_i$. Otherwise $f_i\mid f_i'$ by Lemma~\ref{lem:retain}. A strict increase gives at least $11 f_i'-16 f_i\ge3 f_i'$. With unchanged field degree and positive decrease of dimension we have $f_i=f_i'\le\Delta_i$, and the left side is at least $-5f_i$. With both dimensions unchanged identify the unchanged slot by the intervening section isomorphisms, so $S_i'\le J_i'\le S_i$. A change of order then decreases $r_i$ by at least one.

The non-self-duality terms lose at least $H_*-\Delta$, since a return to non-self-dual type requires $2u_i'\le u_i$ by Lemma~\ref{lem:retain}. The pair terms lose at least $L_*-(d-1)\Delta$. For an old link which breaks, at least one slot halves, so the new pair cost is at most $\Delta_i+\Delta_j$. All unchanged pair statuses have nonincreasing cost. These estimates and the coefficient of $\sum u_i$ give \eqref{eq:potential-drop}.

\begin{lemma}[Aggregate structural index]\label{lem:indexsum}
At the next natural node
\[
                        \log_p[J':D']\le5F_*+L_* .
\]
In particular $\sum_{\rm nodes}\log_p[J:D]=O_d(\NN)$ on the path, counting the first node by \eqref{eq:index}.
\end{lemma}
\begin{proof}
The local index $[J_i':S_i']$ is one off $\mathcal F$ by the
inclusion in the preceding argument. Otherwise it is at most
$p^{4 f_i'}$ by Lemma~\ref{lem:normalizer}.

It remains to bound the joint index beyond the local indices. Put $J_0=J'\cap\prod_i S_i'$. Clearly $[J':J_0]\le\prod_i[J_i':S_i']$. On each support of $D'$ pick one representative position. Multiply an element of $J_0$ by the unique element of $D'$ making all its representative coordinates trivial. Since $D'$ is normal, such a corrected element centralizes $D'$. Its commutator with any element of $D'$ belongs to $D'$ and is trivial at all representatives. The remaining coordinates therefore lie in their respective centers, each of order at most $p^{f_i'}$.

Compare each remaining coordinate with the representative of its current support. If they were previously unlinked, pay its $f_i'$ from their link event in $L_*$. If they were previously linked and both dimensions stayed unchanged, the entire intervening subgroup still satisfies the old exact diagonal relation between these coordinates. A trivial representative forces the other coordinate to be trivial. In the last possibility the two old equal dimensions and the two new equal dimensions show both have decreased, so pay the $f_i'$ from $F_*$. This bounds $\log_p[J_0:D']$ by $F_*+L_*$ and proves the lemma.
\end{proof}

\subsection{Frame choices and the size of the tree}

For a frame choice with a next natural node, Proposition~\ref{prop:fail} or Lemma~\ref{lem:ordinary-charge} gives one of the payments in Definition~\ref{def:progress}. Here $X$ is the factor paying for the observation. For a small-support continuation take $X$ to be any constrained factor whose slot decreases by a constant fraction, giving the first payment as well. Each continuing index, including the auxiliary choices and the bounded number of same-degree sections, has logarithm $O_d(\du_X)$ on that interval. In the distinct case either output has prime dimension at least that of the second factor. In the repeated case all choices fit the budget of the common output factor. All restrictions of Lemma~\ref{lem:middle} are completed and merged locally in Proposition~\ref{prop:low}. If the first payment in Definition~\ref{def:progress} applies, the loss in \eqref{eq:potential-drop} is at least $\delta\du_X$. Otherwise a new link or new self-duality uses a new dimension greater than $(1-\delta)\du_X$, giving an even larger loss. All these logarithmic charges therefore sum to $O_d(\NN)$. The last natural node with no later one on this path costs at most $O_d(\NN)$ once. A field comparison alone incurs no continuing branch index. All choices of orientation were merged first. Local enumeration of potential tests is also excluded from the number of continuing branches, since the procedure chooses just one failed test or high parameter.

The preliminary slot refinements cost $O_d(\NN)$ in total branching logarithm on the path by Section~\ref{sec:structure}. This includes a factor of two for any ordinary proper flag split, charged to at least one dimension of decrease. Combining with Lemma~\ref{lem:indexsum}, the product of the actual same-degree branching bounds on every path is $p^{O_d(\NN)}$. Enumerations are regarded as successive levels, so an auxiliary coset in which a low comparison is used is charged only for the children of that coset. Calls in a sequence of fibres are all counted as children even though they depend on earlier results. In particular, if $b_v$ counts the children of a branching vertex $v$ and $\mathcal P_i$ are the successive natural potentials, every root-to-leaf path $\pi$ satisfies
\[
 \sum_{v\in\pi:\,b_v>0}\log_p b_v
 \ \le\ C_d'\left(\NN+\sum_{i}(\mathcal P_i-\mathcal P_{i+1})\right)
 \ =\ O_d(\NN).
\]
The first term includes preliminary reductions, the first structural index and the last unfinished interval. Local work that has already returned a single coset contributes to the cost of a vertex, without introducing children at this degree.

The depth is $O_d(1+\NN)$. A preliminary slot decrease consumes at least one dimension. Between consecutive natural nodes a continuation with no slot decrease restricts the joint image properly. For the field comparison this is Proposition~\ref{prop:fieldexit}. In the remaining such cases at least one nonzero frame in a nontrivial natural action has been fixed. If all four quantities on the right of \eqref{eq:potential-drop} were zero, every old link would be preserved by Lemma~\ref{lem:retain}, no new link would occur, and the group orders at each position would be unchanged. The products $D$ and $D'$ would therefore have equal order, which is impossible after a proper restriction. Thus each interval loses at least one unit of the integer potential. There are only boundedly many bookkeeping levels per step. Divide unit mass equally among the children at each branching. Since a leaf receives at least the reciprocal of the maximum path product, the number of leaves, and hence the number of nodes up to this polynomial depth factor, is $p^{O_d(\NN)}$.

\subsection{Input lengths across degree drops}\label{sec:data-cost}

Write $T_j(N,S)$ for the worst-case time at degree at most $j$,
with original prime dimension at most $N\ge1$ and explicit input
length at most $S\ge2$ bits, including the field encoding.
In the current degree $j$ take $N=\NN$. The bound we prove is
\begin{equation}\label{eq:inductive}
                       T_j(N,S)\le p^{C_j N} S^{k_j}.
\end{equation}
The constants $C_3,k_3$ are those of Interface~\ref{int:cubic},
increased to cover the elementary input and output operations.
For $0\le i<3$ set $(C_i,k_i)=(C_3,k_3)$.

\paragraph{What is passed at the same degree.}
Compress subgroup generators in the original faithful coordinates by
adjoining an element only when it lies outside the subgroup so far.
Each enlargement at least doubles the order. Thus
$1+N^2\log_2 p$ generators suffice. Keep a representative and
compress the source generators of a union incrementally.
For the retained elements compute the matrices and translations by
constructive membership and the cocycle law. Store products in a
shared straight-line program. A call uses local generator names,
and its output program refers to the caller's names by substitution
of pointers. There is no expansion into words or copying of the
history into the next input.

At entry to a degree problem the fixed-label flag has at most $S$
nonzero steps. The current subgroup and target on each fibre can be
expressed on the input spaces of this problem. For a continuing
single product the ambient dimension is at most $N^j$, with at most
one extra affine coordinate. Compose the two maps presenting a
section, take inverse images and rebase on this product. The number
of maps describing the current slots is bounded in terms of $j$.
Necessary comparisons return a coset for a verification of the
\emph{original} equation. In particular their field arrays do not
become part of the next verification. This gives a polynomial bound
in $S$ on the data passed at the same degree, independent of the
path length. Here and below one may include $N$ in $S$ by using
the explicit basis encoding.

\paragraph{What is passed to a smaller degree.}
Contract all strict degree calls to single operations in the tree,
recording their argument sizes. Each of the following three
quantities is bounded by a common
\begin{equation}\label{eq:localsize}
                         B_j=p^{\alpha_j N}S^{b_j}
\end{equation}
for constants $\alpha_j,b_j\ge1$ depending only on $j$.
The quantities are the remaining work, the number of strict calls
and the largest bit length of any one of their inputs.
Indeed the preceding tree bound gives $p^{O_j(N)}$ vertices per
initial product. Their computations have the local bounds established
above, on the rebased data. In \eqref{eq:field-cost}, building
$f(h-1)$ labelled copies and trying $h$ target orientations
increase these local bounds only by fixed powers of $fh$.
In \eqref{eq:multiplicity} the copies sum over the layers.
The fixed-label flag adds at most a factor $S$.
Returned group elements can be compressed by the callee before
return, with only their current coordinates and program references
passed back. Thus \eqref{eq:localsize} can be fixed before choosing
$C_j,k_j$. Keep a separate program for each call. Each program
references its own local records, inputs and child outputs, so
addressing uses $O(\log B_j)$ bits per local reference.

Each strict call has moving dimension at most $N$ by
Section~\ref{sec:interfaces} and \eqref{eq:regular}. The independent
form comparisons in Lemma~\ref{lem:match} may use $2N$, counting
the faithful space and the form letter. These are terminal calls of
degree at most two. In particular the copies of $E/K$ do not
multiply $N$.

\paragraph{The recurrence.}
For $j\ge4$ put $D_j=\max(C_{j-1},2C_3)$ and keep the constants
nondecreasing. Substituting \eqref{eq:inductive} in
\eqref{eq:localsize} gives
\begin{align*}
 T_j(N,S)
   &\le B_j+B_j\,p^{D_j N}B_j^{k_{j-1}}\\
   &\le 2p^{(D_j+(1+k_{j-1})\alpha_j)N}
                          S^{(1+k_{j-1})b_j}.
\end{align*}
As $S\ge2$, we can take
\begin{equation}\label{eq:cost-recursion}
  C_j=D_j+(1+k_{j-1})\alpha_j,\qquad
  k_j=(1+k_{j-1})b_j+1 .
\end{equation}
In particular a degree-$(j-2)$ call with an input factor
$p^{cN}$ contributes $c k_{j-2}N$ in the exponent from this
factor, even when all of it consists of fixed labels.
Only a strict drop leads to such a substitution. We iterate
\eqref{eq:cost-recursion} at most $d-3$ times before reaching the
cubic base.

Returning through \eqref{eq:balance} gives
$p^{O_d(en)}\poly_d(\size)=q^{O_d(n)}\poly_d(\size)$ with the
complete output of Theorem~\ref{thm:main}.

%% file: article/12-applications.tex
\section{Consequences over every finite field}\label{sec:applications}

Assume Interface~\ref{int:cubic}. Fix $d\ge4$ and let $m$
bound each of at most $d$ moving $\kq$-dimensions. In the statements below a prescribed subgroup is given by generators in the indicated product, with its block diagonal faithful representation. If extra faithful coordinates of dimension $s$ are required, replace $m$ by $m+s$ in the bound. On success the output includes the full source stabilizer in
the prescribed group. On failure one further comparison of the
source with itself gives this stabilizer if desired.

\begin{corollary}[Tensor isomorphism]\label{cor:ti}
Transport of two order-$d$ tensors with independent changes of basis, a simultaneous change of basis, any identification of repeated slots, any dual slots, or any prescribed subgroup of the joint action can be computed in time $q^{O_d(m)}\poly_d(\size)$.
\end{corollary}
\begin{proof}
Use the direct sum of the different moving spaces for faithfulness. It has dimension at most $dm$, so $n\le 2dm$. Represent contravariant slots by $g^{-T}$ in column coordinates. The same group element acts at every specified occurrence. Use $N=Z$, $P=0$, and zero translation in Theorem~\ref{thm:main}. Standard generators of full general linear groups can be obtained within this bound by elementary matrices and diagonal scalings. If an allowed finite group also permutes the $d$ slots, its permutation quotient has order at most $d!$. One may enumerate its cosets, keeping the same complete-coset convention.
\end{proof}

\begin{corollary}[Homogeneous polynomials]\label{cor:poly}
For formal homogeneous degree-$d$ polynomials on $V=\kq^m$ the same bound holds for equivalence under linear substitutions, in every characteristic and under any specified subgroup of $\GL(V)$.
\end{corollary}
\begin{proof}
Use the left action $(g\cdot f)(v)=f(g^{-1}v)$, interpreted as formal substitution. The multiplication map
\[
         (V^*)^{\otimes d}\twoheadrightarrow\Sym^d(V^*)
\]
has kernel generated by differences of tensors permuted in their factors. Sorting monomials gives explicit quotient coordinates in all characteristics.

If $p\nmid d!$, equivalently $p>d$, averaging by $(d!)^{-1}\sum_{\pi\in S_d}\pi$ identifies this quotient with the symmetric tensors, and normalized polarization is valid. If $p\mid d!$, use the quotient directly. Neither that averaging nor recovery from diagonal evaluation of a symmetric multilinear form is used. For example, the full mixed polarization of the nonzero formal monomial $X_1^d$ is zero when $p\mid d!$. The quotient works even when distinct formal polynomials define the same function on $\kq^m$.
\end{proof}

\paragraph{If equality of polynomial functions is intended.}
For this different input convention, take a further quotient by the kernel of reducing modulo $X_i^q-X_i$ for all $i$. Monomials reduce by mapping a positive exponent $a$ to $1+((a-1)\bmod(q-1))$ and leaving zero at zero. The reduced monomials are independent as functions by the one-variable root bound in each variable. The kernel is stable under substitutions by invertible matrices. Only monomials of total degree at most $d$ need be stored. This extra quotient can therefore be computed within the same bound. For $d<q$ no reduction is necessary. This issue is separate from divisibility of $d!$.

\begin{corollary}[Exterior powers and alternating forms]\label{cor:alt}
Transport in $\bigwedge^d V$ and equivalence of alternating $d$-linear forms in $\bigwedge^d V^*$ have the same bound, including characteristic two and $p\mid d!$.
\end{corollary}
\begin{proof}
For $W=V$ or $V^*$ use the tensor algebra quotient by $w\otimes w$ in adjacent positions. In a basis impose the repeated-index relations and $e_i\otimes e_j+e_j\otimes e_i=0$ on adjacent pairs. Sorted distinct indices give a basis. In characteristic two cancellation of signs alone would allow repeated indices. Alternating forms vanish when two arguments agree. The determinant pairing identifies $\bigwedge^d V^*$ with the dual of $\bigwedge^d V$ in every characteristic. When $p\nmid d!$ one may also use the normalized alternating projector. When $p\mid d!$ the quotient and determinant pairing remain valid without normalization. If $d>m$ the space is zero.
\end{proof}

%% file: article/a-subspaces.tex
\section{Computing the two subspaces}\label{app:subspaces}

There are two computational claims behind Proposition~\ref{prop:ordinary}.
The algorithm on affine subquotients needs the largest maximizers for
a given list of subspaces. For an ordinary tensor we can instead
construct a covering pair with the asserted dimensions after one scan
of the contractions.

For a matrix space $\mathcal M\le\Hom(U,V)$ put
$\mathcal M A=\sum_{M\in\mathcal M} M(A)$ for $A\le U$.
We use the deterministic algorithm of Ivanyos, Qiao and Subrahmanyam
\cite[Thm.~1.5 and Cor.~1.7(2)]{IQS} to maximize
$\dim A-\dim\mathcal M A$ and return a maximizing $A$.
This takes polynomial time in the explicit data over any finite field.
For rectangular matrices pad with zero rows or columns. Zero rows
have no effect. Every optimum contains the added zero columns in its
domain since adjoining them increases dimension without enlarging the
image. Projecting away those columns subtracts exactly their number
from the optimum.

\subsection{The largest intersection maximizer}\label{app:list}

Let $D_1,\ldots,D_L\le V$ be a nonempty list, allowing repetitions, and $t=\dim V$.
For $t>0$ put $c=2(t+1)$ and $h=(t+1)L-1$. Use the space of maps
\[
     \bigoplus_{j=1}^L D_j^{\oplus c}\longrightarrow V^{\oplus h}
\]
spanned by placing the inclusion of one input copy into one output
copy, separately for all pairs. For a source $A$ let $W_A$ be the
sum in $V$ of its coordinate projections. The image span is
$W_A^{\oplus h}$ and $A\le\bigoplus_j(D_j\cap W_A)^{\oplus c}$.
Conversely, taking the latter direct sum for an arbitrary $W$ in
place of $W_A$ gives image dimension at most $h\dim W$.
Thus maximum deficiency is the maximum of
\[
  c\sum_j\dim(D_j\cap W)-h\dim W
   =(t+1)\left(2\sum_j\dim(D_j\cap W)-L\dim W\right)+\dim W .
\]
The integer tie break gives the unique largest maximizer in
\eqref{eq:two-slope}. For any optimal source, $W_A$ is this
maximizer. For $t=0$ take zero. This construction is polynomial in
$L$ and the explicit input length. In Section~\ref{sec:ordinary-node}
we have $L\le p^{\NN}$.

\subsection{A covering pair in one scan}\label{app:weighted}

For a tensor $x$ as in Proposition~\ref{prop:ordinary}, call
$(W_1,W_2)$ a cover if quotienting by the two spaces kills $x$.
For positive weights $c_1,c_2$ let $s(x)$ denote the minimum of
$c_1\dim W_1+c_2\dim W_2$ over covers. On a contraction $T$ put
$w(T)=\sum_{i=1}^2 c_i\dim\operatorname{supp}_i(T)$.
We claim that
\begin{equation}\label{eq:weighted-mean}
                    s(x)\le\mathbb E_\ell w(x_\ell).
\end{equation}

For $x\ne0$ take $b$ with $B=x_b\ne0$ and write $\pi_i$ for
quotienting just position $i$ by $C_i=\operatorname{supp}_i(B)$.
For any $T$ one has
\begin{equation}\label{eq:two-cuts}
        w(T)+w(T+B)\ge w(B)+w(\pi_1 T)+w(\pi_2 T).
\end{equation}
Indeed in the first flattening the intersection of the column spaces
of $T,B$ has dimension equal to the rank lost from $T$ on applying
$\pi_1$. The row intersection has dimension at most the rank lost
on applying $\pi_2$, since the rows of $B$ lie in $C_2\otimes Z$.
Substitute these losses in the rank inequality in the proof of
Proposition~\ref{prop:ordinary}. Repeat on the second axis and add
with weights. This gives \eqref{eq:two-cuts}.

A cover on $\pi_i x$ lifts to one on $x$ for an extra cost
$c_i\dim C_i$. Both quotient problems have smaller total dimension.
Averaging \eqref{eq:two-cuts} at $T=x_\ell$, using uniformity of
$\ell+b$, and inducting from $x=0$ gives
\[
   2\mathbb E_\ell w(x_\ell)\ \ge\
       w(B)+s(\pi_1x)+s(\pi_2x)\ \ge\ 2s(x).
\]
The two separate quotients in this inequality are essential.

Compute $\mu_i=\mathbb E_\ell\dim D_{i\ell}$ for both axes in a
single pass through $Y^*$. If either is zero, $x=0$ and we return
two zero spaces. Otherwise use $c_i=1/\mu_i$.
By \eqref{eq:weighted-mean} every minimum cover satisfies
\[
           \frac{\dim W_1}{\mu_1}+\frac{\dim W_2}{\mu_2}\le2 .
\]
In particular each of the two dimension bounds holds separately.

It remains to select a minimum cover covariantly in polynomial time
after the scan. Let $\mathcal M\le\Hom(X_2^*,X_1)$ be spanned by
contracting $x$ against a basis of $(Y\otimes Z)^*$. A pair covers
$x$ precisely when $\mathcal M(W_2^\perp)\le W_1$. Thus with
$n_i=\dim X_i$,
\[
       s(x)=c_2 n_2-\max_{A\le X_2^*}
                  \big(c_2\dim A-c_1\dim\mathcal M A\big).
\]
The objective is supermodular by the image rule for sums and the
inclusion for intersections. Choose its largest maximizer $A$ and
return $(\mathcal M A,A^\perp)$. This definition commutes with the
basis changes of the proposition. The two means are themselves
invariant under those changes.

For the computation, all comparisons of costs of pairs of dimensions
are determined by the position of $c_1/c_2$ among the fractions
$j/i$ with $1\le i\le n_1$, $1\le j\le n_2$. At equality take the
fraction itself. In an open interval take the mediant of the endpoints,
using $0/1$ and $1/0$ at the extremes. This preserves all ties.
Use the resulting positive integer numerator and denominator as
$c_1,c_2$ for optimization only. Each is at most $2(n_1+n_2)$.

Take $b_2=(n_2+1)c_2+1$ input copies and $b_1=(n_2+1)c_1$
output copies, placing each basis map of $\mathcal M$ separately
in every block. If the coordinate projections of a source $H$ sum
to $A$, its image span is $(\mathcal M A)^{\oplus b_1}$. The
source dimension is at most $b_2\dim A$, attained by $H=A^{\oplus b_2}$.
Hence maximum deficiency maximizes
\[
           (n_2+1)(c_2\dim A-c_1\dim\mathcal M A)+\dim A .
\]
This gives the prescribed tie break on a matrix space of polynomial
size. The scan uses $q^{\dim_q Y}$ contractions, with polynomial work
per contraction and counters of polynomial bit length. All subsequent
work is polynomial in the original input size. This proves the time
bound of Proposition~\ref{prop:ordinary}.

\paragraph{The pairs can differ.}
Take $X_1=X_2=Y=Z=\mathbb F_2$ and $x=1^{\otimes4}$.
The two contractions are zero and one. On either axis both subspaces
maximize the intersection objective, so the largest choice is the
whole line. Choosing the smallest maximizer on both sides would
return $(0,0)$ and fail to cover $x$. The two reciprocal weights
are equal. Covering just the
first axis is optimal and maximizes $A$ in the weighted construction,
which returns $(X_1,0)$. Both pairs satisfy Proposition~\ref{prop:ordinary}.

%% file: article/b-structure.tex
\section{A direct construction of the natural groups}\label{app:structure}

The main proof uses three outcomes of Section~\ref{sec:structure}.
A small slot image can be enumerated and that slot removed.
A split gives two or more smaller sections with an index charged
to the dimension loss. Otherwise the algorithm needs the natural
product with its matrices, links and index bound. We give a second
way to obtain these outcomes. It uses the existence theorem for
primitive groups \cite[Prop.~5.7]{JP}, the classical group facts
specified below and the representation theory already used in
Section~\ref{sec:detect}. It requires neither a constructive
primitive-group oracle nor a numerical value of the constant in
the existence theorem.

\subsection{The operations in Interface~\ref{int:operations}}\label{app:operations}

\paragraph{Permutation operations.}
Use the vectors of each space as a permutation domain. Their
disjoint union has size at most $u p^u$ for nonzero spaces.
Here are details of a deterministic stabilizer chain construction.
Order all points, putting the domain of an extra action first
when its kernel is needed. At each level use the generators in
the current list fixing all earlier points. Compute the orbit of
the next point and store a transporter to each point in the orbit.
For every generator edge from $z$ to $z'$, follow the transporter
to $z$, take the edge, and return by the inverse transporter from
$z'$. The resulting Schreier generators generate the point
stabilizer at this level, by inserting transporters along words.

Reduce each such generator through subsequent levels using the
stored transporters. At a missing image add the residual permutation
to the list and rebuild. Orbit sizes never decrease and one increases
strictly, so there are at most the square of the domain size rebuilds.
With no missing image the chain is exact by the Schreier argument.
This gives orders, stabilizers, kernels and constructive membership.
Keeping the products as straight-line programs also gives lifts.
Compress by adjoining an element only if it increases the subgroup.
Normal closure uses the same test on conjugates. Taking the normal
closure of generator commutators gives the derived subgroup.
Iteration until stable gives the terminal derived subgroup,
denoted $P^{(\infty)}$, in at most $\log_2|P|$ strict decreases.
Breadth-first traversal with subgroup membership gives a coset
action in polynomial time in its index and these bounds.

\paragraph{Finding invariant or permuted summands.}
For a slot $W$, span the orbit of each nonzero vector under its
image $P$. A proper span gives a split. For irreducible $P$,
choose a basis from one such orbit and join each nonbasis orbit
vector to its supporting basis vectors. The connected components
span independent summands. Every minimal dependence is contained
in a component, and each edge belongs to a minimal dependence in
the sense that its two endpoints occur together in one. Thus the
partition is intrinsic to the orbit, and $P$ permutes its parts
transitively. If $P$ preserves a direct sum up to permutation, a
vector in one summand has orbit contained in their union. No
minimal dependence can cross summands, so the search over all
vectors detects such a decomposition.

\paragraph{Generators from a form.}
For $\SL_a(K)$ use elementary matrices. For an isometry group take
a nondegenerate piece of dimension one or two, and try all ordered
images of a basis preserving its restricted form, including quadratic
values. At most $|K|^{2a}$ pairs are tried. Extend each by matching
the orthogonal complements. Witt extension guarantees that these
complements are isometric \cite[Chs.~7--11]{Taylor}. Hyperbolic
decomposition by vector enumeration and matching the anisotropic
remainders of dimension at most two give such an isometry. The
extensions are a transversal for the pointwise stabilizer of the
chosen piece. Compute this stabilizer recursively on its complement
\emph{once} and reuse it for every image. There are at most $a$
levels of $|K|^{O(a)}$ work. In the dimensions used here the derived
groups give $\SU$ and $\Omega$, and the symplectic group is perfect.
This also constructs the needed groups on complements. These
algorithms establish Interface~\ref{int:operations}.

\subsection{Splitting a primitive slot}

For this construction take $A_d=10^{14}(d+1)^3$ and
$T_d=(A_d+6)\NN$. Apply the small-image test and the invariant
and permuted splits of Section~\ref{sec:structure} first. Let $W$
be a remaining primitive slot, $u=\dim_k W$ and $P$ its image.

Try every triple of nonzero vectors $x,v,w\in W$, allowing $v=w$.
Form the subspace
\[
                   C=\Span_k(P_v x\cup P_w x).
\]
Discard the trial if $\dim C>3u/4$. If $\dim C<u/4$, add translates
of $C$ until the dimension first reaches $u/4$. As long as the sum
is proper, irreducibility guarantees that some generator takes a
summand outside the sum. The resulting $B$ has dimension in
$[u/4,3u/4]$. Traverse its orbit, discarding a trial as soon as
the size exceeds $p^{8u}$. On success use the stabilizer and
the two sections $B,W/B$. Every accepted split is valid. All
trials together cost $p^{O(u)}$ times an input polynomial.

We verify what failure means. By \cite[Prop.~5.7(4),(6),(7)]{JP},
once $|P|>|W|^{c}$ for a sufficiently large absolute $c$, there is
a normal quasisimple $S\le P$ with $[P:S]\le p^{5u}$ acting on
$W$ as copies of a single standard module $X$. Indeed in the
semilinear tensor product of that proposition the group $E(B)$
is normal, lies in $P$ and acts only on the large tensor factor.
Taking a basis of the other factor and restricting the extension
scalars gives the stated copies over $k$. They are the natural
classical module over its defining matrix field or the fully
deleted alternating module over $k$. Bounded classical dimension
implies $|P|\le p^{O(u)}$ by the general linear order bound.
In alternating type of degree $t<100p$, use
$t!\le(100p)^t$ and $t\le u+2$ for the same conclusion.

\paragraph{The small tensor factor.}
For comparison, in a tensor decomposition of a primitive slot over
$\mathbb F_{p^g}$ with dimensions $a\ge b\ge2$ and $gab\le\NN$,
the inequality $g(a^2+b^2)>A_d\NN$ implies
\[
  2ga^2>A_d\NN,\qquad b<\sqrt{2\NN/(gA_d)},\qquad
  \log_p|\GL_b(p^g)|<gb^2<2\NN/A_d .
\]
The equal-factor case is excluded by $2ga^2\le2\NN$ when $a=b$.
Where this decomposition is preserved, the smaller projective
action kills every selected quasisimple component. The field
automorphism part is trivial on a perfect group. A nontrivial
projective linear image would have order at least the simple
quotient order in \eqref{eq:natural}. It therefore factors through the residual
quotient. The following search avoids having to find the
decomposition.

\paragraph{Several copies.}
Choose one copy $X$. For $0\ne v\in X$, simplicity gives
$\Span_k(Sv)=X$, so $P_v$ preserves $X$ by normality.
There are $x,v,w$ in this copy with $C=X$.
In linear type take $v=w$ and $x$ outside $Kv$. The special
linear stabilizer of $v$ is transitive outside $Kv$. In formed
type take $v,w$ a hyperbolic pair and $x$ singular on another
pair. The orbit under $S_v$ contains all singular vectors in
$v^\perp$ outside $Kv$, by Witt extension and the component
corrections in Section~\ref{sec:blocks}. These vectors span
$v^\perp$ even over $k$. Singular vectors in the nondegenerate
remainder span it by the spare-plane argument, and subtracting a
vector there from its translate by a multiple of $v$ supplies
$Kv$. The two hyperplanes obtained from $v,w$ sum to $X$.
In alternating type use the classes of $e_1-e_2,e_3-e_4,e_5-e_6$.
The two stabilizers give all differences on two overlapping sets
covering all letters, and these span the deleted module.
Thus $\dim C\le u/2$ and every translate is $S$-invariant.
The chosen sum has orbit size at most $[P:S]\le p^{5u}$.

\paragraph{One alternating copy.}
Choose a set of letters $I$ of size $j$ divisible by $p$ with
$t/3\le j\le5t/12$, possible since $t\ge100p$.
Take $v=w$ the class of its indicator and $x$ the class of a
difference supported on $I$. The two coordinate classes of $v$
have distinct sizes, even modulo constants. Thus
$S_v=(\mathrm{Sym}(I)\times\mathrm{Sym}(I^c))\cap\mathrm{Alt}_t$.
Its derived group is the product of two nonisomorphic simple
alternating groups. Since $P_v$ normalizes $S_v$, it normalizes
$\mathrm{Alt}(I)$ separately. Hence it preserves the span of
$(g-1)W$ for $g\in\mathrm{Alt}(I)$. This is exactly the image
of the sum-zero space on $I$. Differences are obtained by moving
one letter of a difference whose other letter is outside $I$.
The orbit of $x$ under $\mathrm{Alt}(I)$ spans this same space.
Consequently $C$ has dimension $j-1$ in the accepted interval
and orbit size at most $[P:S]2^t\le p^{8u}$.
This finds the split without recognizing the permutation action.

\subsection{Verifying the classical alternative}

After an unsuccessful search compute $S=P^{(\infty)}$.
In the remaining large case this equals the single natural group.
That group is perfect, and its normalizer modulo it is solvable
of order at most $p^{4f}$ by Lemma~\ref{lem:normalizer}.
These facts use just the given natural representation.

Test irreducibility of $S$ by orbit spans. Solve for its commuting
algebra. Evaluation on any nonzero vector is injective on that
algebra by irreducibility, so we can even enumerate its elements
to check the field operations. Let $K$ be this field,
$f=[K:k]$, $a=u/f$. In a $K$-basis try the classical groups of
Section~\ref{sec:structure}. Solve for invariant bilinear and
Hermitian forms by linear equations, using the fixed field for
the involution. A nonzero such form is nondegenerate by
irreducibility, and forms with the same sesquilinearity differ
by scalars since their ratio commutes with $S$. Try the scalar
multiples. In characteristic two solve for invariant quadratic
refinements with a given polar form by equations on the coefficients.
Two such refinements differ by the square of an invariant linear
functional, which must vanish. An odd-dimensional quadratic
letter with polar radical cannot occur here.

Verify each candidate by group orders and generator membership,
using Appendix~\ref{app:operations}. Require $a>A_d$ and
\eqref{eq:natural}. In the promised large case these follow from
$|P|>p^{T_d}$ and $|Z(S)|\le p^u$. If all trials fail the
preceding alternatives prove $|P|\le p^{O_d(u)}$.
Enumerate this image and drop the degree. In particular the
algorithm never needs the constant $c$ in the primitive group
theorem.

\subsection{Recovering the links}

Suppose every slot passed the single-copy test. We record why
the diagonal identifications can be found over the prime field,
even if the field degrees are large.

\begin{lemma}[Small prime-field representations]\label{lem:small-letter}
Let $\widetilde S$ be the finite simply connected group for one
of the verified natural groups on $K^a$. Every nontrivial simple
$k\widetilde S$-module of dimension at most $fa$ is the underlying
prime-field natural module or its dual, pulled back to $\widetilde S$.
\end{lemma}
\begin{proof}
Write $h$ for the degree of the group parameter field, so $f=h$
except in unitary type where $f=2h$. Use the finite restriction
and tensor product theorems as in Section~\ref{sec:detect}. In an
absolutely simple constituent there are $h$ restricted digits.
A nonzero digit has dimension at least $a$ and has dimension
greater than $2a$ unless it is natural or dual natural.

For this last assertion, in type $A$ a nonconstant weight tuple
without an entry of multiplicity $a-1$ has at least $\binom a2$
permutations. In types $B,C,D$ of rank $s$, a weight with two
through $s-2$ nonzero coordinates has at least $\binom s2$ Weyl
translates. With $s-1$ or $s$ nonzero coordinates there are at
least $2^{s-2}$ sign choices, including for half-integral spin
weights. All these bounds exceed $2a$. The remaining nonzero
highest weights are $m$ times the natural weight or its dual,
$1\le m<p$. For $m\ge2$ lowering once at the occupied end gives a
weight with entries $m-1,1$ there, or their reversed negatives.
It occurs since raising back acts on the highest vector by the
nonzero scalar $m$. Its orbit gives the larger bound. For $m=1$
the natural and dual modules have dimension $a$.

If $r$ digits are nonzero, scalar Frobenius rotates their support
modulo $h$. At the wrap it applies the defining diagram automorphism
or the identity, both preserving nonzero digits. This follows by
raising the twist exponents by one and using the finite fixed-point
relation and uniqueness of restricted digits. The orbit has size at
least $h/r$, since each period sends a fixed occupied index to an
occupied index. All conjugates occur in the scalar extension of
the given prime-field module. For $r\ge2$ its dimension would be
at least $(h/r)a^r>2ha\ge fa$. For $r=1$ a digit of dimension
greater than $2a$ is likewise impossible. Every remaining twist
occurs in the scalar extension of the prime-field natural module
or its dual. These modules are simple by Section~\ref{sec:blocks}.
The disjointness of absolute constituents established in
Section~\ref{sec:detect} proves the claim.
\end{proof}

Take $D=J^{(\infty)}$. It projects onto the verified local
groups $S_i=J_i^{(\infty)}$. Modulo their centers its image is
a subdirect product of nonabelian simple groups and hence a
product of diagonal groups on disjoint classes of slots. Indeed
on adding a coordinate the kernel over the preceding product
projects normally onto a subgroup of the new simple group.
The full image adds an independent factor. For trivial image
the new coordinate is a simple quotient of the preceding product,
so exactly one of its factors supplies it.

For each diagonal factor take the terminal derived subgroup of
its preimage in $D$. It is perfect, projects trivially outside
the indicated positions and surjects onto each corresponding
$S_i$ by perfection of $S_i$. Its kernel on the simple factor is
central. The product of these subgroups is $D$, since it exhausts
the image modulo the joint center and $D$ is perfect.

Choose a position of largest prime dimension in one such component.
The finite simply connected group at this position is the universal
central cover of the simple quotient in our ranks
\cite[Thm.~6.1.4]{GLS}, see also \cite[Prop.~2.54]{Joh}.
Its homomorphism to the component is onto by perfection.
Every position in the component pulls back to a nontrivial simple
of no larger prime dimension. Lemma~\ref{lem:small-letter} now
identifies each with the chosen letter or its dual. All kernels
agree, so any one of these positions is faithful on the component.

In computation solve the intertwiner equations on pairs of
$D$-slots, also with a dual. A nonzero solution is an isomorphism.
Independent components cannot be identified by this test. Take
one representative per class, use its coordinates throughout
and lift generators by constructive membership. Finally
$[J:J\cap\prod_i S_i]\le p^{4\sum_i f_i}$.
Multiply by an element of $D$ to make every representative
coordinate trivial. The corrected element centralizes $D$ since
all its commutators with $D$ lie in $D$ and vanish at the
representatives. Each remaining coordinate is therefore in $Z(S_i)$,
of order at most $p^{f_i}$.
Thus $[J:D]\le p^{5\sum_i f_i}\le p^{5d\NN}$.
The same aggregate index argument applies on every recursive path.
The only extra continuing split costs at most $8u$ in logarithmic
index and saves at least $u/4$ dimensions. This supplies the
three outcomes with the bounds used in Section~\ref{sec:algorithm}.

%% file: article/c-reproduction.tex
\section{Reproducing the finite checks}\label{app:reproduce}

Use Python 3.9 or later with assertions enabled. From the directory
containing \texttt{verify.py}, run the following commands.
\begin{quote}
\small
\begin{verbatim}
python3 -B audit/check_submission.py --check
python3 -B verify.py --only ordinary budget primitive --compare
python3 -B verify.py --only reading_graph field_cosets star --compare
python3 -B verify.py --only star_cosets transport --compare
python3 -B verify.py --compare
\end{verbatim}
\end{quote}

The first command checks the two constructions of Appendix~\ref{app:subspaces}
on all $65\,536$ binary tensors of format $2^4$. The pairs differ on
$65\,355$ inputs. Both satisfy the dimension and covering assertions
on every input. The same script checks the boundary in the orbit
argument of Proposition~\ref{prop:top-functional} on the split
quadratic space of $2\times2$ matrices with form $\det$.
Over fields of orders $2,3,4,5,9$, the two special linear groups
acting on the left and right have one orbit on nonzero singular
vectors and two orbits on maximal totally singular planes.

Over these five fields the script also tests the affine action in
Section~\ref{sec:fibre-example} on a two-dimensional fibre.
For all $7\,539$ source and target pairs, correcting the lifts of
the quotient solutions gives exactly the transporter found by
enumeration. It checks the two extensions in
Lemma~\ref{lem:remove-edge} on all row and column pairs in two
coordinates, retaining the full prime-field tensor. A separate
enumeration tests the inequality for $\Psi$ in
Section~\ref{sec:overview-budget} on abstract dimension and link data.

The next three commands select tests of primitive slots, affine
readings, field orientations, scalar corrections and full cosets.
The last runs all 64 families. The standard library suffices.
We also used generative AI to construct test cases and implement
the exhaustive comparison of the two covers.
See the \hyperref[disc:scope]{disclosure}.
The exact records are \texttt{logs/submission.json} and
\texttt{logs/results.json}. These checks cover finite examples
and individual routines. The general transporter and the external
cubic theorem are outside their scope.
\IfSet{\ArtifactURL}{The code is available at
\expandafter\url\expandafter{\ArtifactURL}.}